\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools,enumitem,booktabs,longtable,array}
\usepackage[margin=28mm,headheight=15pt,footskip=12mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,56,91}
\definecolor{refblue}{RGB}{27,78,108}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=refblue,urlcolor=refblue,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[2]
\setlist{topsep=5pt,itemsep=2pt}
\usepackage{mathrsfs}

\hypersetup{pdftitle={Boundary Correspondences and Graded Multiplicities for Deligne-Lusztig Galleries},pdfauthor={Yifeng Zhang},bookmarksdepth=2}
\title{\bfseries Boundary Correspondences and Graded Multiplicities for Deligne--Lusztig Galleries}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The cohomology of a Deligne--Lusztig gallery depends on the maps between its boundary strata.
Passing to a parabolic cover or allowing singular closed positions makes the construction of these maps essential.
We express the graded multiplicities for every unipotent coefficient on a positive parabolic ribbon as an exact quotient of polynomials obtained from finite intersection matrices, using chains of divisorial valuations to transfer the coefficient projector.
For a central longest element we compute the corrections to half-twist translation, prove equality at the lowest weight in types $B_2$ and $G_2$, and establish full equality for every single closed position on products of chains of types $A_1,A_2,A_3$ in split semisimple groups.
\end{abstract}

\section{Introduction}

The cohomology of the flag varieties of Deligne and Lusztig
\cite{DL} gives virtual characters by taking alternating sums.
To determine an individual degree one must control cancellation.
Digne, Michel and Rouquier \cite{DMR} introduced a completed
positive braid monoid allowing orbit closures as well as open
relative positions. They obtained weighted trace identities
and described the cohomology in a number of low ranks.
Digne and Michel \cite{DM2006,DM} developed the endomorphisms
and the parabolic construction, including induction in stages.
The generic theory of Brou\'e, Malle and Michel \cite{BMM}
organizes the constituents by induction series.

Explicit degree formulas for special periodic varieties
include the type $A$ induction of Dudas \cite{DudasA}
and the full-twist theorem of Bonnaf\'e, Dudas and Rouquier
\cite{BDR}. For classical elements see also
\cite{ZDisjoint,ZDegrees,ZRepeated}. The formulas conjectured
by Craven \cite{CravenI,CravenII} use roots of generic
degrees. In a different direction, concentration and the
geometric image of braid actions have been studied in
\cite{Ete,BZ,ZThreeB}. For integral powers of a relative
half twist the degree and weight are known in terms of
two generic degree invariants
\cite[Theorem~4.1]{ZThreeA}.
Here the input for a general ribbon includes the equations
of the group and its endomorphism. The resulting finite
formula does not require concentration or a prediction of
the degrees from generic polynomials.

We use correspondences on smooth projective galleries.
Pair strata and their intersection matrices were used in
\cite[Theorem~5.1]{ZConcentration} and
\cite[\S3]{ZGalleries}. Partial compactifications studied in
\cite{ZCuts} illustrate the role of the restriction maps.
For an arbitrary coefficient the projector on an inner
gallery must be transferred through a finite quotient. Its
two projections can have very different orders along the
boundary. The residue description in logarithmic cohomology
\cite{Illusie} gives the determinants on smooth pairs. We
derive a formula on successive normalizations, using
alterations \cite{deJong} to prove the comparison. The
intersection products use \cite{Fulton,OlssonBM}.

A second problem arises even for constant coefficients.
The resolution of a singular closed position by simple
steps changes its ordinary cohomology. We construct a
filtered complex with maps on products of chains before
identifying adjacent ends. Weight separation
\cite{WeilII,BBDperverse}, the geometry of convolution fibres
\cite{DCHL} and the trace formalism \cite{Varshavsky} then
give matrices for the induced maps. Rouquier
\cite[\S2.2, Proposition~2.1, Corollary~2.2 and
Theorem~2.3]{RouqMot} already gives semisimplicity and
rational, prime-independent joint characters for these
galleries. Our construction recovers the individual scalar
actions by intersection numbers. For a central longest
element we compare the two filtered complexes associated
with half-twist translation. The comparison uses the pure
formula and the mixed-word example of \cite{ZThreeA}.
The factor distinguishing two neighboring degrees is
already forced by \cite[Proposition~3.3.27]{DMR}. The
question is how to determine the maps, and hence the
coefficients of the discrepancy.

Let $G$ be a connected
reductive group over $\overline{\mathbb F}_p$ and $F$ an isogeny such
that $F^\delta$ is a split Frobenius of cardinality $q^\delta$,
where $q>1$. Write $\Gamma=G^F$, $K=\overline{\mathbb Q}_\ell$
for $\ell\ne p$, $(W,S)$ for the Weyl system of a stable Borel
pair, and $\phi$ for the diagram action of $F$. For $I\subseteq S$
let $W_I$ be the standard parabolic subgroup, $w_I$ its longest
element and $\underline w$ the positive braid lift of $w$.
Write $w_0=w_S$, $\Delta=\underline{w_0}$ and $N=\ell(w_0)$,
using $\ell(\,\cdot\,)$ for the length function.

Call a character unipotent if it occurs in a toral
Deligne--Lusztig character with trivial torus coefficient.
A gallery is a sequence of flags with final flag the
$F$-image of the first. An open letter $w$ prescribes
relative position $w\in W$, and a closed letter $\bar w$
allows all positions below or equal to $w$ in Bruhat order.
We take the constant sheaf on the whole closure. For a word
$b$ of these letters let $P_\xi(b)$ record the multiplicity
of an irreducible $\Gamma$-module $V_\xi$ in compactly
supported cohomology, using $h^it^{j/2}$ for degree $i$
and Frobenius weight $j$. The length $L$ is the sum of the
lengths of its letters.

For parabolic induction a positive ribbon $\mathbf b$ from
$I$ to $\phi I$ is a product of shortest lifts carrying
successive simple systems to their predecessors. Let $Y$ be
its finite cover of the parabolic gallery, with rational Levi
group $M$ acting on the right, as specified in
Section~\ref{sec:prelim}. For a simple $KM$-module $V_\theta$
we use the tensor convention
$H_c^*(Y,K)\otimes_{KM}V_\theta$, where the right action
on cohomology is inverse pullback. Write $P_{\rho,\theta}(z,t)$
for its $\rho$-multiplicity polynomial, using $z$ in place of
$h$. For unipotent $\theta$ choose a closed simple Levi gallery $Q_\theta$ on which
$\theta$ occurs, and write $B_\theta(z)$ for its cohomological
multiplicity polynomial. Form the quotient
$U_\theta=(Y\times Q_\theta)/M$ for the action
$m:(y,c)\mapsto(ym^{-1},mc)$. Write $P^\theta$ for the
correspondence induced by the central idempotent of $\theta$
on the second factor. For a gallery $U$ and a projector $P$
let $\mathcal N_\rho(U,P;z,t)$ denote the polynomial of
block ranks in \eqref{eq:det-degree}, putting weight $t^{j/2}$
on row $j$.

For any unipotent label $\xi$ write $a_\xi,A_\xi$ for the
least and greatest exponents of its generic degree and set
$D_\xi=2N_\xi-A_\xi$, $k_\xi=D_\xi-a_\xi$, where $N_\xi$
counts the positive roots in its own group.
For the half twist assume $w_0$ central and take $\rho$
unipotent. Write $E$ for the
unsigned Ennola permutation of unipotent characters
\cite[Theorem~3.3]{BMM}. Put
\[
 \lambda=E(\rho),\qquad
 P_0=P_\lambda(b),\qquad P_1=h^{-D_\rho}t^{-k_\rho/2}
                                     P_\rho(\Delta b).
\]
Let $m$ be the minimum length of an open word detecting
$\lambda$, that is, having nonzero $\lambda$-multiplicity.

\begin{theorem}\label{thm:main}
\leavevmode\begin{enumerate}[label=\textup{(\roman*)}]
\item
For every positive parabolic ribbon and irreducible unipotent
$\theta$ one may choose $Q_\theta$ of length at most
$\ell(w_I)$. The exact polynomial quotient
\[
        P_{\rho,\theta}(z,t)=
        \frac{\mathcal N_\rho(U_\theta,P^\theta;z,t)}
             {B_\theta(zt^{1/2})}
\]
is given by finite intersection matrices. The required boundary
maps are sums of cycles weighted by determinants of successive
orders along chains of prime divisors.
\item
For any word of open and closed positions, including singular
closed positions, the same kind of finite data determines
$P_\xi(b)$ and the split Frobenius action on each nonzero
weight multiplicity space. If $w_0$ is central, the matrices
determine the unique pair $J_0,J_1$ with nonnegative integral
coefficients in $h,t^{1/2}$ and disjoint monomial supports
such that
\[
                 P_0+(1+h)J_0=P_1+(1+h)J_1 .
\]
A monomial $h^{p+j}t^{j/2}$ in a correction satisfies
$p\ge0$, $j\ge m$, $j\equiv m\pmod2$ and
$2p+j\le 2L-m-2$.
\item
Under the same centrality assumption the two tables agree at
weight $2L-m$. They agree at weight $m$ for open words, for
arbitrary words when $\lambda$ occurs on rational complete
flags, and for arbitrary words in types $B_2$ and $G_2$,
including the forms with interchanged simple reflections.
In these rank-two cases with $m>0$, Corollary~\ref{cor:gaps}
computes the multiplicity from changes of letters and the
gaps between closed letters.
\item
If $G$ is split semisimple with $w_0=-1$, the tables agree
in all degrees and weights for any single closed position
$\bar w$ supported on a product of standard chains of types
$A_1,A_2,A_3$. The equality persists under insertion of open
or closed simple letters shortening $w$ on the corresponding
side, as in Theorem~\ref{thm:small-chains}. The two singular
cases $3412,4231$ can have nonzero odd-degree terms.
\end{enumerate}
\end{theorem}

Section~\ref{sec:prelim} records the conventions and theorems
used in the two constructions. Section~\ref{sec:direct-degrees}
gives the matrix formula and the application to periodic
constants. Section~\ref{subsec:transfer} constructs the
transfer on boundary rows. Section~\ref{sec:projector}
treats arbitrary unipotent coefficients.
Section~\ref{sec:correction} constructs the maps for singular
positions and computes the ranks for $3412$ and $4231$.
Section~\ref{sec:bottom} bounds the lowest weight and
computes it in rank two. Section~\ref{sec:eigen} recovers
Frobenius for an arbitrary completed word.

\section*{Use of AI}

During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\section{Preliminary}\label{sec:prelim}

\subsection{Geometric and representation-theoretic inputs}

We collect the facts used in the proofs, together with our
normalizations. All operations on sheaves are derived unless
the sheaf itself is specified. For a complex $A$ our convention
is $H^i(A[r])=H^{i+r}(A)$. A filtration of a complex means
successive distinguished triangles. Write $\mathcal B=G/B$
for the variety of Borel subgroups. The diagonal $G$-orbits
in $\mathcal B^2$ are indexed by relative position in $W$.
Bruhat order is the closure order on these orbits. Equivalently
$x\le y$ if a reduced expression for $y$ contains a reduced
expression for $x$ as a subword. A gallery of relative
positions is a sequence of flags with the prescribed positions
between successive terms and with last flag the image of the
first under $F$. Replacing an orbit by its closure gives a
closed position. Open and closed positions can be concatenated
in the completed monoid of \cite[\S2.1.2]{DMR}.

Fix a split power of Frobenius defined over $\mathbb F_Q$,
enlarging the field so that the correspondences in use are
defined there. A generalized eigenvalue of weight $j$ has
absolute value $Q^{j/2}$ under every complex embedding.
The Tate twist $(1)$ divides eigenvalues by $Q$.
Purity of a complex of weight $M$ means the upper weight
bound $M$ and the dual upper bound $-M$ for its Verdier
dual. On a point this says that cohomology in degree $i$
has weight $M+i$. Proper direct image preserves purity.
Smooth pullback preserves it and smooth surjective pullback
detects it \cite{WeilII,BBDperverse}. A smooth projective
variety has pure cohomology of weight $i$ in degree $i$.
When an alternating restriction complex has such groups
in each row indexed by $i$, the first differential stays
in the row and the later ones vanish by the weight difference.

\subsection{Ribbons and covering varieties}

Fix a stable Borel pair $B\supset T$ and write $P_I=L_I U_I$
for the associated parabolic with unipotent radical $U_I$.
We recall the conventions of \cite[\S\S5--8]{DM}. The positive
braid monoid is generated by $S$ subject to the Coxeter braid
relations, without the order-two relations. Its length function
is denoted by $\ell$, as is the Coxeter length on $W$.
A simple ribbon $\underline u:I\to J$ has $u$ shortest in
$W_I u W_J$ and carries the simple roots of $J$ to those of
$I$. A positive ribbon has a factorization into these arrows.
Intertwining simple roots gives the braid relations
$\underline u\,s=s'\underline u$ for corresponding generators.
Use the $F$-equivariant Tits lifts of \cite[Proposition~7.14]{DM}
and their multiplicative extension to braids. Write a ribbon as
$\mathbf b=\underline u_1\cdots\underline u_l$ with successive
types $I_0=I,\ldots,I_l=\phi I$. Allow a step equal to one.
The cover $Y=\widetilde X_G(I,\mathbf b\phi)$ is the variety of
lists of cosets $g_jU_{I_j}$ with $g_lU_{I_l}=F(g_0)U_{\phi I}$
and
\[
         g_{j-1}^{-1}g_j\in U_{I_{j-1}}\dot u_j U_{I_j}.
\]
Set $b=u_1\cdots u_l$, $\dot b=\dot u_1\cdots\dot u_l$,
$F_I=\operatorname{Ad}(\dot b)F|_{L_I}$ and $M=L_I^{F_I}$.
Left multiplication by $\Gamma$ commutes with the right action
of $M$ by $g_j\mapsto g_j m_j$, where $m_0=m$ and
$m_j=\dot u_j^{-1}m_{j-1}\dot u_j$. The quotient $X$ is the
variety of the corresponding parabolic flags in relative positions
$u_j$ and $Y\to X$ is a finite torsor. Inserting intermediate
flags in a length-additive product gives canonical identifications
\cite[Theorem~6.2, Lemmas~7.11 and~7.18]{DM}. For $I=\varnothing$
the quotient is a complete-flag gallery.
We use the standard action of a left group on cohomology by
inverse pullback. For a right translation $y\mapsto ym$, direct
pullback is a left action $S_m$ and inverse pullback is a right
action. Thus on using the latter action on cohomology the
invariants of a contracted product are given by a balanced tensor
product. All finite group modules over $K$ are semisimple.

We use two properties of the parabolic construction.
First, a prefix of a ribbon can be moved past the remaining
factors by applying $F$ to that prefix. This induces a map of
covering varieties, compatible with the change of Levi by
the product lift of the prefix. On cohomology the map is
invertible \cite[Definition~7.21 and Lemma~7.22]{DM}.
Second, inserting a ribbon inside a Levi gives a contracted
product of the outer cover and the inner variety
\cite[Propositions~7.19 and~7.24]{DM}. Here $Y\times_M Z$
means the quotient of $Y\times Z$ by
$(y,z)\mapsto(ym^{-1},mz)$. Its compact cohomology is the
invariant part of the tensor product, by finite descent and
averaging.

\subsection{Ribbons, extensions and unipotent labels}

Write $\Pi_I=\underline{w_0}^{\,2}\underline{w_I}^{\,-2}$.
Periodicity of a ribbon refers to a fixed pair of positive
integers $(d,k)$ with
\[
        (\mathbf b\phi)^d=\Pi_I^k\phi^d,\qquad \phi^d I=I .
\]
A proper extension replaces $I$ by $J\subsetneq I$ and
$\mathbf b$ by $\mathbf v\mathbf b$ with $\mathbf v$ positive
in the braid monoid of $W_I$, satisfying the same conditions
for $J$. Allow also $(I,1)$ as the identity extension.
The absence of a proper extension is called non-extendability.
The ribbon criterion, the product with an inner ribbon and
the complete-flag refinement are those of \cite[Theorem~8.3,
Proposition~7.19 and Corollaries~7.20, 7.33]{DM}.

We use the coordinate form of transitivity
\cite[Lemma~2.1]{ZThreeA}.
If $Z$ is a gallery in $L_I$ with endomorphism $F_I$, with
open or closed positions on possibly partial flags, form the
gallery whose prefix is $Z$ and whose remaining steps are
the open ribbon on the transported refinements.
It is the contracted product $Y\times_M Z$. Indeed over
the torsor a choice of representatives $g_j$ reads the
prefix in the initial Levi flag variety via $g_0^{-1}$.
After the prefix, its last refinement transports uniquely
by conjugation with $\dot u_1\cdots\dot u_j$ at cut $j$.
The terminal condition on the complete gallery induces
the $F_I$-condition on the prefix. Changing the lift of
the torsor gives the diagonal $M$-action. We use the
tensor convention throughout. In the direct-pullback
notation of \cite{ZThreeB} our coefficient $\theta$ gives
$\mathcal V_{\theta^\vee}$.

Two consequences for periodic ribbons will be used.
By \cite[Corollary~11.1]{ZThreeB}, distinct
degrees of the quotient $X=Y/M$ have disjoint constituents,
even in the extendable case. For a non-extendable ribbon and
a unipotent coefficient, the multiplicity spaces are
concentrated in one degree for each $\rho$ and have weight
$(2k/d)(k_\rho-k_\theta)$
\cite[Theorem~10.4 and
Corollary~10.5]{ZThreeB}. In this
formula take $N$ for each label in its own group. For an
orbit of $r$ isomorphic factors permuted by Frobenius the
generic degree of the return group is evaluated at $x^r$.
Duality preserves these degree invariants.
If $m'=2k/d$ is an integer, the actual degree is
$m'(D_\rho-D_\theta)$ for arbitrary periodic ribbons, by
\cite[Theorem~4.1]{ZThreeA}.

For split general linear groups we use the principal
series parametrization by partitions, with one row denoting
the trivial character. On rational partial flags the
multiplicity is the dimension of the corresponding Young
subgroup invariants. Induction from a split parabolic
corresponds to induction of symmetric group modules,
by the Hecke correspondence and deformation
\cite{DMbook,GeckMalle}. We use Young's rule and the
one-box branching rule \cite{MathasHecke}. In the toral
formula the multiplicity of label $\nu$ in the virtual
character $R_w$ is the value $[\nu](w)$ of the Specht
character. In an open positive word one takes the Weyl
image of the word \cite[Corollary~7.32]{DM}. We also use
the elementary hook formula of Dudas
\cite[Conjecture~1.4 and Theorem~3.1]{DudasA}, with its
initial case from \cite[Theorem~4.2 and Remark~4.4]{BDR}.
In split $\mathrm{GL}_{n+1}$ let $\mu$ be a partition of
$n+1-d$ and take the set $X_\mu=\{\mu_i+r-i:1\le i\le r\}$
after padding by zeros until it contains $0,\ldots,d-1$.
For each $x\in X_\mu$ with $x+d\notin X_\mu$ replace
$x$ by $x+d$. The resulting partition labels a constituent
of the elementary $d$-induction, once in degree
\begin{equation}\label{eq:elementary-hook}
  2\big(n+x-\#\{y\in X_\mu:y<x\}\big)
       -\#\{y\in X_\mu:x<y<x+d\}.
\end{equation}
See \cite[(10.2)]{ZThreeB} for this convention.

\subsection{Closed correspondences, weights and maps}

For later use we fix our cycle and filtration conventions. On
a smooth projective variety $A$ of dimension $d_A$ the trace
pairing identifies $H^i(A,K)^\vee$ with
$H^{2d_A-i}(A,K)(d_A)$. A cycle on $A\times B$ of codimension
$d_A$ thus acts without shift from $H^*(A)$ to $H^*(B)$ by
pullback, cup product and integration over $A$. More
generally, codimension $c$ gives a shift of cohomological
degree by $2(c-d_A)$ and a Tate twist $(c-d_A)$ on the
target. A morphism $A\to B$ of smooth projective varieties
of pure dimensions $d_A,d_B$ has graph of codimension $d_B$.
Thus proper pushforward raises degree by $2(d_B-d_A)$ with
twist $(d_B-d_A)$, and the transpose graph has codimension
$d_B$ in $B\times A$. The latter acts by unshifted pullback,
since the first factor now has dimension $d_B$.
Composition uses intersection on the triple product followed
by projection. We use \cite[Chapters~8 and~15]{Fulton} for
intersection products and the Riemann--Roch formula. With
$\mathbb D_X K$ denoting the dualizing complex of a variety
$X$, our Borel--Moore group is
$H^{\rm BM}_j(X,K)=H^{-j}(X,\mathbb D_X K)$. Proper maps
push forward its classes, and smooth pullback of relative
dimension $d$ raises the index by $2d$ with twist $(-d)$
on the resulting group. An irreducible $d$-dimensional
subvariety defines a class in $H^{\rm BM}_{2d}(X,K)(-d)$
\cite{OlssonBM}. An affine paving is a finite filtration by
closed subvarieties with successive differences affine spaces.
Localization then gives bases by the closures of these spaces
and odd Borel--Moore homology vanishes.

Use middle perversity. On a smooth dense stratum of dimension
$d$ the perverse intersection complex of the closure restricts
to $K[d]$. A pure proper direct image of a shifted constant
sheaf on a smooth variety splits geometrically into shifts of
simple perverse sheaves. Its perverse cohomology of index $a$
is pure of weight $a$ plus the original weight
\cite[5.4.1--5.4.6]{BBDperverse}. We use ordinary geometric
maps with the action of Frobenius when calculating a filtration.
In particular, taking the fixed space of geometric maps is
distinct from taking a derived Hom over the finite field.
We describe the filtered complexes used for this purpose in
Section~\ref{sec:correction}.

\subsection{Filtrations and the boundary}

We recall the forms of the geometric results used below.
For a simple normal crossings divisor, the intersection of
any $a$ distinct components is smooth of codimension $a$
when nonempty. The alternating restriction complex on the
intersections, starting with the ambient space, resolves
extension by zero from the complement. Its stalk at a boundary
point is the augmented complex of the simplex of divisors
through the point. On the ordinary-cohomology side the
logarithmic residue description \cite[Theorem~7.2]{Illusie}
identifies the local degree-one generators with Kummer
classes of the boundary parameters. In degree $a$ one takes
their exterior products. Under pullback, the coefficients
on degree-one classes are the vanishing orders. We use the
alteration theorem \cite[Theorem~4.1 and Remark~4.2]{deJong}
to compare a projective integral variety with boundary to
a smooth projective one with a normal crossings boundary,
by a proper generically finite dominant map. The degree
includes the inseparable degree.

For proper maps from smooth varieties we use the decomposition
theorem in the form stated above and the cycle description of
maps by Borel--Moore homology. In particular, fibre pavings
give even cohomology and Tate classes as in \cite{DCHL}.
Pullback of cohomological correspondences through the smooth
maps and transverse squares below is compatible with the
cycle classes \cite{OlssonBM,Varshavsky}. To handle finite
filtrations and their maps we work with complexes of sheaves
in a model for the constructible derived category
\cite[Proposition~6.8.14 and Remark~6.8.15]{BSpro}.
The filtration on a complex of maps is by increase of the
filtration index. Its associated graded consists of the maps
between graded pieces with the prescribed index difference.
We give the lifting argument in
Lemma~\ref{lem:deletion-tower}.

\subsection{Labels for the odd orthogonal examples}
In split type $B$ we use the symbol convention of
\cite[\S4.4]{GeckMalle} and \cite[\S\S2.5, 4.4]{ZDegrees}.
A symbol consists of two unordered rows of distinct
nonnegative integers, up to a simultaneous shift that adds
one to every entry and adjoins zero to both rows. With $l$
entries in total its rank is their sum minus $(l-1)^2/4$.
The absolute difference of the row lengths is odd. A row
$\{a_1<\cdots<a_m\}$ encodes the partition with parts
$a_j-j+1$ in reverse order, omitting zeros. The row is
called a beta-set for that partition. Reading the longer
row first gives a bipartition. Difference one gives the
principal series and difference three the series of the
cuspidal unipotent character of rank two. Its cuspidal symbol
is $(\{0,1,2\},\varnothing)$. In these series ordinary
Harish--Chandra induction along a split line adds one box
to either partition, with multiplicity one. Equivalently,
one raises an entry by one within its row, avoiding occupied
positions and shifting first if necessary.

\subsection{Two convolution conventions}\label{sec:coeff-small}
For the inclusion $j_x$ of the orbit of $x$ in $\mathcal B^2$
write $\Delta_x=j_{x!}K[\ell(x)]$ and
$\nabla_x=Rj_{x*}K[\ell(x)]$. Juxtaposition means convolution
with compact supports over the middle flag and no shift.
The unit is the constant sheaf on the diagonal. For sheaves
on pairs of flags put
$\iota(B)=(B,F(B))$ and $\mathcal T(A)=R\Gamma(\mathcal B,\iota^*A)$.
The functor is equivalently $Rp_*f^*$ on equivariant categories
for $p(P,gF)=gF$ and $f(P,gF)=(P,gF(P))$, by Lang's theorem.
For $D=\dim G-N$ its left adjoint $\mathcal L$ is
$Rf_!p^*[2D](D)$. We use the following filtration
\cite[Lemma~2.2]{ZThreeA},
\cite[Lemmas~7.1--7.2]{ZThreeB}.
At position $x$ the terms of $\mathcal L\mathcal T(A)$
are obtained from
$\Delta_x A\Delta_{\phi(x)^{-1}}$
by tensoring with the compact cohomology of the intersection
of the two Borel subgroups and shifting by
$[2D-2\ell(x)](D)$. The intersection has dimension
$D-\ell(x)$. The one-letter rules use
$\nabla_s\Delta_s=\mathbf1(-1)$ and the two diagonal pieces
$\mathbf1[1]$, $\mathbf1(-1)$ of the cone of
$\Delta_s\to\nabla_s$. They follow from the cohomology
of a punctured normal line in a panel.

The perverse normalization instead uses convolution
$\odot$ with shift $[-N]$, the standard
$D(\Delta)=\Delta_{w_0}[N]$ and the same evaluation
$T=\mathcal T$. For $r_\rho=N-A_\rho$, central $w_0$ and
a pure equivariant kernel $\mathcal K$ of weight zero,
\cite[Theorem~3.3]{ZThreeA} gives
\[
 \dim\operatorname{Hom}_\Gamma
      (V_\rho,H^{j+r_\rho}T(D(\Delta)\odot\mathcal K))
   =\dim\operatorname{Hom}_\Gamma
      (V_{E(\rho)},H^jT(\mathcal K)).
\]
The left side is the dimension of a space of weight
$j+k_\rho$, the right side of weight $j$. The same theorem
uses purity under convolution, with the weight reduced by $N$
at each convolution. The weighted Euler relation for arbitrary
words is \cite[Proposition~3.3.27]{DMR}. The shortest open
words for a unipotent label are reduced, share one twisted
conjugacy class and detect that label in degree and weight
equal to their length \cite[Proposition~3.3.21 and
Corollary~3.3.22]{DMR}. The same words are shortest for
the dual. We use these facts to compare the extreme rows.
By \cite[Proposition~8.4]{DM2006}, a positive open gallery
is irreducible when its support meets every diagram orbit
of simple reflections. The support consists of the simple
generators in any positive expression. We use this criterion
on a Levi subgroup to compute degree zero.

\subsection{Rotation on a split parabolic of type \texorpdfstring{$A_3$}{A3}}
\label{sec:small-trace}
We record the part of the trace construction used in
Propositions~\ref{ex:singular-closed} and~\ref{prop:4231}. Assume $G$ split
semisimple with $w_0=-1$. Choose a standard chain $s_1,s_2,s_3$
of type $A_3$. The rank exceeds three since $-1$ is not the
longest element of $A_3$ on its reflection space. In
$X^*(T_0)\otimes K$, for the torus $T_0$ of the chosen Borel pair,
take permutation coordinates $x_1,\ldots,x_4$ such that
$x_i-x_{i+1}$ is the $i$th simple root of this chain. Choose
a nonzero fixed vector as their sum, and adjoin the remaining
fixed directions. Denote the polynomial ring on these
generators by $R$, with generators in degree two.

Use unshifted convolution. For $I$ in the chain let $B_I$ be
the constant kernel on pairs of flags defining the same
parabolic of type $I$, and write $B_i=B_{\{s_i\}}$. We
abbreviate sets of simple reflections by their indices.
Equivariant cohomology identifies $B_I$ with
$R\otimes_{R^{W_I}}R$ and products with tensor products
over $R$, including all homogeneous maps
\cite[proof of Proposition~5.2]{ZThreeA}.
Diagonal restriction $m_I:B_I\to\mathbf1$ is multiplication.
Pullback along an endpoint projection to a common parabolic
inserts units between the endpoint factors.

For $\lambda=E(\rho)$ evaluate either on the $\lambda$-space,
or on the $\rho$-space after prepending the unshifted open
kernel of $w_0$ and subtracting $D_\rho,k_\rho$ from degree
and weight, respectively. Denote the resulting graded functor
by $U$. On products of the indicated kernels these are twisted traces with $\tau=q,-q$, respectively.
In detail, $D_\tau$ fixes unshifted products and multiplies
a homogeneous map of degree $a$ by $\tau^{a/2}$. Moving $X$
from the end gives natural isomorphisms
$U(A X)\simeq U(D_\tau X\, A)$, compatible with composition
of moves. In particular a right variable acts by $\tau$ times
the left variable. The proof of
\cite[Proposition~5.2]{ZThreeA} uses only
the split Frobenius and $w_0=-1$ for this rotation rule.
The special shape in that proposition is needed for its
dimension tests only.

For reference, a map $f:A X\to D_\tau X\, A'$ acts from
$U(A)$ to $U(A')$ by the horizontal operator $[X,f]$.
Insert $X X^\vee$ on the right using coevaluation, apply $f$,
rotate $X^\vee$ to the front and evaluate the resulting
dual pair. The following identities precede the special
dimension tests in the proof of
\cite[Lemma~5.1]{ZThreeA}. Put $v=\tau^{-1}$.
The space $V=U(\mathbf1)$ is a left module for the Hecke
algebra of $\mathfrak S_4$ with $(T_i+1)(T_i-v)=0$.
We use the inversion anti-involution $T_w\mapsto T_{w^{-1}}$
so that operators compose from right to left. The class
$[B_I,1]$ acts by $p_I=\sum_{w\in W_I}T_w$.

For a homogeneous basis $a_l$ of $R$ over $R^{W_I}$, with
$a_0=1$, let $L_l:B_I\to B_I B_I$ insert $a_l$ in the
middle. Write $\pi_l$ for the corresponding projection.
Then $[B_I,\pi_l][B_I,L_j]=\delta_{lj}v^{\deg a_j/2}p_I$.
The maps $[B_I,L_l]$ split $U(B_I)$ into copies of $p_IV$
shifted up by $\deg a_l$ by
\cite[(5.1)]{ZThreeA}. For $I=\{i\}$ use
$1,x_i$. On the middle factor $\pi_1$ is the divided difference
$\partial_i=(1-s_i)/(x_i-x_{i+1})$, since it kills $1$ and
takes $x_i$ to $1$. This is integration over the panel up to
sign, as $x_i$ pairs to one with the simple coroot. We fix
the sign by $\partial_i(x_i)=1$.

\section{A finite formula for actual degrees}\label{sec:direct-degrees}

For the first construction let $Y$ denote the cover of
a positive parabolic ribbon $\mathbf b$ with rational Levi
group $M$ and quotient $X$. We first suppress the weight
variable by setting $t=1$.

For a left irreducible $M$-module $V_\theta$ set
\[
 P_{\rho,\theta}(z)=\sum_i z^i
 \dim\operatorname{Hom}_\Gamma
       (V_\rho,H_c^i(Y,K)\otimes_{KM} V_\theta).
\]
The right action on cohomology is the one induced by inverse
pullback for the right action on the variety. Thus
$P_{\rho,1}$ refers to $X$. We give an expression in terms of
intersection numbers of closed galleries and determinants. For
constant coefficients it uses one extra closed parabolic step.
The version for every unipotent $\theta$ uses one further construction
with proper maps. No geometric cohomology group or rank of a restriction
map is an input to the expression.

The input consists of equations for the group and the isogeny
with the chosen Borel pair, numbered simple roots and Tits lifts,
the ribbon and the two character labels. All finite groups and
their ordinary character tables can themselves be recovered
from these data. Solve the fixed-point equations over the
algebraic closure and form the class algebra over the algebraic
numbers. Its simultaneous eigenlines give the primitive central
idempotents $e$. The dimension of the corresponding irreducible
is the square root of the dimension of $eK\Gamma$, and the
trace of $g$ on $eK\Gamma$ divided by that square root is its
character value. This applies equally to $M$. A label may be
specified by its idempotent.

The standard subgroups can be recovered from the input. Put
$U=[B,B]$ and let $B^-$ be the opposite Borel containing $T$.
Use
\[
 P_J=\bigcup_{w\in W_J}B\dot wB,\qquad
 L_J=P_J\cap P_J^-,\qquad
 U_J=U\cap\dot w_J U\dot w_J^{-1},
\]
where $P_J^-$ is obtained from $B^-$ using the same $W_J$.
These identities follow from the root subgroup decomposition.
The closures of products of commutators of elements of $B$
are nested irreducible varieties. When their dimensions first
agree, the common closure is stable under all commutators and
is $[B,B]$. For $H=B,P_J$ or $U_J$ one can
embed $G/H$ as a locally closed orbit in a Grassmannian.
Choose a finite-dimensional left-translation-stable subspace
$D$ of the coordinate ring of $G$ containing generators of
the ideal $\mathcal I(H)$. The coefficient spaces of the
coproducts of the generators suffice by coassociativity.
The subspace $D\cap\mathcal I(H)$ has scheme stabilizer $H$.
Indeed stabilizing the subspace preserves the ideal it
generates, hence also the translated subgroup, and evaluating
at the identity forces membership in $H$. The converse holds
over every base algebra as well. The orbit map therefore
identifies the homogeneous space with the orbit, giving
charts in which incidence conditions are obtained by constructible
elimination of representatives, retaining all open conditions.

\subsection{Closed galleries and a matrix formula}

For the invariant cycle map on pairs see
\cite[Proposition~3.4.2 and Remark~3.4.3]{DMR}.
We use the explicit closure basis and intersection matrices of
\cite[Theorem~5.1]{ZConcentration} and \cite[\S3]{ZGalleries}.
A gallery consists of flags $B_0,\ldots,B_t$ with $B_t=F(B_0)$.
An open letter $s$ requires relative position $s$ and a closed
letter $s$ allows positions $1,s$. We also allow a single closed
parabolic step of type $I$ requiring the two flags to project to
the same point of $G/P_I$. It has dimension $\ell(w_I)$ in
the space of choices of the next flag. The other letters have
dimension one. Let $U$ be the resulting gallery, $\overline U$
the gallery with all letters closed and $D_A$ the intersection
of the equality divisors indexed by $A$ among the originally
open letters. Thus $D_\varnothing=\overline U$. Let $n$ be the
sum of the dimensions of the steps.

All $D_A$ are smooth projective of dimension $n-|A|$, and the
boundary has simple normal crossings. Indeed before the endpoint
condition the closed paths are iterated smooth flag bundles.
Imposing any of the equalities deletes those steps. In each case
the endpoint map is transverse to the graph of $F$. Along the
diagonal $G$-orbit the normal differential surjects since
$1-dF$ is invertible on $\operatorname{Lie}(G)$, as a power of
$F$ is an ordinary Frobenius. This also proves the assertion
on crossings using the expected codimensions of all intersections.
The divisors may be disconnected.

For two such closed galleries, vary first the flags of the first
gallery and then those of the second, recording at each stage the
position $x$ of the two current flags. Start at $x_0\in W$ and
end at $\phi(x_0)$. A left step with parabolic subgroup $W_J$
allows any $x'\in W_J x$ and contributes
$\ell(x')-\min_{v\in W_J x}\ell(v)$ to the dimension. A right step
uses $x W_J$ instead. The simple steps use singleton $J$.
These rules list locally closed pair strata. Their reduced closures
of codimension $c$ give a basis of
\[
  H^{2c}(D_A\times D_B,K(c))^\Gamma.
\]
The odd invariant cohomology vanishes.

Here are details verifying the extra step in this statement. With a
pair of initial flags fixed, the possible next flags of prescribed
position form a Schubert cell in the fibre $P_J/B$ relative to
the Borel induced by the stationary flag. Its dimension is the
length difference above. The cell varies locally trivially in
the \'etale topology over the position orbit by transport under
$G$. Thus the based path space $T_0$ without the endpoint condition
is smooth, nonempty, and has only $H^0=K$. If $P_*$ is the starting
pair and $P_{\rm end}(t)$ is the final pair, form
\[
 T_1=\{(t,g):gF(P_*)=P_{\rm end}(t)\},\qquad
 T_2=\{(t,a):(t,a^{-1}F(a))\in T_1\}.
\]
The first space is a torsor over $T_0$ under the connected solvable
stabilizer of $F(P_*)$ of torus rank $r=\operatorname{rank}(G)$,
so its ordinary Poincar\'e polynomial is $(1+z)^r$ by the Gysin
sequence. The second is a Lang covering of the first with group
$\Gamma$. It maps by $(t,a)\mapsto at$ to the desired stratum $S$
as a torsor under the stabilizer of $P_*$, of the same dimension
and torus rank. This proves the dimension and smoothness assertions.

For a flag varying on $S$, write $c_B$ for the linear map taking
characters of a fixed maximal torus to the first Chern classes
of the associated line bundles. At fixed position $x$ the classes
on the second flag are those of the first composed with $x$,
by restricting each line bundle to the stabilizer of a base pair.
Using the stationary second flag in the first half of the path gives
$c_{F(B_0)}=c_{B_0}w$ for some $w\in W$. It also equals
$c_{B_0}F^*$. The operator $F^*-w$ on the rational character space
is invertible, since $F^*$ is a positive scalar greater than one
times a finite-order normalizer of $W$. Thus these Chern classes
vanish. They include all character classes for the second torsor.
The Gysin argument splits off its exterior torus cohomology
$\Gamma$-equivariantly, by averaging lifts of generators. Passing
to invariants in $H^*(T_2)$ and cancelling $(1+z)^r$ now gives
$H^*(S)^\Gamma=K$ in degree zero only. The strata admit a closed
filtration by Bruhat order in all recorded positions. The
Borel--Moore localization sequence, followed by duality on the
smooth projective product, gives the asserted basis by closure
classes. This is the proof of \cite[Theorem~5.1]{ZConcentration}
with the rank-one cell replaced by the indicated Schubert cell.

For a directed pair $A\to B$ use the basis cycles $Z$ of codimension
$\dim D_A$ in $D_A\times D_B$. For reverse cycles $V$ use
$B(Z,V)=\deg(Z\cdot{}^t V)$. To compose $Z$ with $Y'$ directed
from $B$ to $C$, solve
\[
  B(Y'Z,V)=
  \deg\bigl(p_{12}^* Z\cdot p_{23}^*Y'\cdot p_{31}^*V\bigr)
       \qquad(V:C\longrightarrow A).
\]
Here the projections are on the ordered factors of
$D_A\times D_B\times D_C$. These equations and matrix composition
on the indices give an algebra $\mathcal E$. Indeed, K\"unneth
and duality identify it with
\[
 \mathcal E_K=\bigoplus_j
       \operatorname{End}_\Gamma\left(\bigoplus_A H^j(D_A,K)\right).
\]
The projection formula gives the composition equation. The pairing
is the supertrace of the composite, nondegenerate on opposite
rectangular blocks as it is ordinary trace times
$(-1)^j\dim V_\rho$ on the multiplicity block of $\rho$ in
degree $j$. This also expresses any invariant cycle in the lists
by its pairings. All intersection numbers here can be evaluated
from equations by \cite[\S3]{ZGalleries}. In brief, form reduced
closures by elimination and use the Euler characteristic of the
derived tensor product of the structure sheaves on the smooth
projective ambient product. Riemann--Roch gives the required
degree because the leading Chern characters are the cycle classes
and the sum of the codimensions is the ambient dimension
\cite[Chapter~15]{Fulton}. Coherent Euler characteristics and
the finitely many required Tor sheaves are computed by graded
presentations and Hilbert polynomials. In ambient dimension
$d_0$ take graded free syzygies through step $d_0+1$ over the
homogeneous coordinate ring of the ambient product and
sheafify. Higher Tor vanishes on stalks by regularity
\cite[Tag 065U]{Stacks}. For three sheaves first take the
alternating sum of Tor for two of them, then apply the same
operation to the third. This uses only additivity in the
Grothendieck group.

Let $1_a$ project to all $|A|=a$, and form $\partial_a$ from the
transpose graphs of $D_{A\cup\{r\}}\hookrightarrow D_A$ with signs
$(-1)^{|\{s\in A:s<r\}|}$. Choose a common finite field of
definition $\mathbb F_Q$ over which all strata, the group action
and all letters are defined, using a power of $F$. The transpose
graphs of its Frobenius give a diagonal element $\Phi$.
It acts by scalars on the multiplicity blocks above, since every
basis correspondence is defined over this field and commutes with
Frobenius. Compute its minimal polynomial by taking successive
powers in $\mathcal E$. Write $\Lambda$ for the distinct roots.
With $[g]$ denoting the graph of $g$ on each diagonal component, put
\[
 p_{\rho,j}=
 \frac{\dim V_\rho}{|\Gamma|}\sum_{g\in\Gamma}
      \chi_\rho(g^{-1})[g]\,
 \sum_{\substack{\xi\in\Lambda\\|\xi|=Q^{j/2}}}
      \prod_{\eta\in\Lambda\setminus\{\xi\}}
            \frac{\Phi-\eta}{\xi-\eta}.
\]
Only the central sum of graphs is needed as an invariant cycle.
The absolute values are in a complex embedding. Purity
\cite{WeilII} separates the degrees. Write
$E_a=1_a p_{\rho,j}\mathcal E_K$ and
$b_{\rho,j}=\sqrt{\sum_a\dim E_a}$. Omit a zero block.
All maps below on $E_a$ are by left multiplication, and absent
indices stand for zero. For any matrix $A$ with algebraic entries
define
\[
 \nu(A)=
 \sum_{s=1}^{\min(\#\mathrm{rows},\#\mathrm{columns})}
 \left(1-\prod_{|R|=|T|=s}
           {\bf1}_{\det A_{R,T}=0}\right).
\]
Let $P_a$ be invariant degree-preserving correspondences on the
terms of index $a$, commuting with the alternating differential.
In the first application $P_a=1_a$. Define the explicit polynomial
\begin{equation}\label{eq:det-degree}
 \mathcal N_\rho(U,P;z)=
 \sum_{a,j}\frac{z^{a+j}}{b_{\rho,j}}
 \left[
 \nu\begin{pmatrix}\partial_a&0\\P_a&\partial_{a-1}\end{pmatrix}
 -\nu(\partial_a)-\nu(\partial_{a-1})\right].
\end{equation}
The matrix in brackets goes from $E_a\oplus E_{a-1}$ to
$E_{a+1}\oplus E_a$.

\begin{lemma}\label{lem:det-degree}
Suppose the maps $P_a$ induce on the second page of the boundary
spectral sequence the action of an idempotent $P$ on $H_c^*(U)$
preserving the filtration. Then $\mathcal N_\rho(U,P;z)$ counts
the multiplicities of $\rho$ in its image, in actual degrees.
\end{lemma}

\begin{proof}
The resolution of extension by zero by the alternating restrictions
gives $E_1^{a,j}=\bigoplus_{|A|=a} H^j(D_A,K)$ converging to
$H_c^{a+j}(U,K)$. Purity forces all differentials after the first
to vanish. The matrix count $\nu$ is ordinary rank. Projecting
the image of the displayed block matrix onto its first coordinate
leaves kernel $P_a(\ker\partial_a)+\operatorname{im}\partial_{a-1}$
in the second. The difference of the three ranks therefore gives
the rank induced on homology. Left multiplication on a full matrix
block repeats this computation once per column, namely
$b_{\rho,j}$ times. Finally an idempotent preserving a finite
filtration has image of dimension equal to the sum of the image
dimensions on its successive quotients.
\end{proof}

\subsection{Constants on every periodic parabolic variety}

Let $\mathscr U_I$ be the gallery with a single closed parabolic step of
type $I$ followed by a simple expression of the positive braid
$\mathbf b$ with all its letters open. Put
$\mathscr A_\rho(z)=\mathcal N_\rho(\mathscr U_I,1;z)$.
The geometric formula \cite[proof of Corollary~7.33(iii)]{DM} gives
\begin{equation}\label{eq:coarse-polynomial}
 \mathscr A_\rho(z)=P_{\rho,1}(z)\sum_{x\in W_I}z^{2\ell(x)}.
\end{equation}
Indeed, apply \cite[Lemma~2.1]{ZThreeA} to the
unrestricted pair of complete Levi flags with its two
endpoints related by $F_I$. The fibre after trivializing the $M$-torsor
is $L_I/B_I$, whose cohomology is trivial as an $M$-module
because $L_I$ is connected. The Schubert cells give the stated
polynomial. The argument uses no periodicity.

\begin{corollary}[The degree for periodic constants]\label{thm:ext-degree}
For every periodic ribbon the criterion for occurrence in
$H_c^*(X,K)$ is $\mathscr A_\rho(1)>0$. Each constituent
occurs in the single degree
\[
    \frac{\mathscr A_\rho'(1)}{\mathscr A_\rho(1)}-\ell(w_I).
\]
If $(J,\mathbf v)$ is any extension, the multiplicity
polynomial for the extended quotient is
\begin{equation}\label{eq:extension-positive}
 \sum_{\theta\in\operatorname{Irr}(M)}
       P_{\rho,\theta}(z) B_\theta(Z;z),\qquad
 B_\theta(Z;z)=\sum_s z^s
      \dim\operatorname{Hom}_M(V_\theta,H_c^s(Z,K)),
\end{equation}
where $Z=X_{L_I}(J,\mathbf v\psi)$ with $\psi$ induced by $F_I$.
\end{corollary}
\begin{proof}
The disjointness and the decomposition for the extension
are \cite[Corollary~11.1]{ZThreeB}, with the
dual on the coefficient absorbed by our tensor convention.
The involution $x\mapsto w_Ix$ pairs the exponents in
the flag polynomial of \eqref{eq:coarse-polynomial} to
sum to $2\ell(w_I)$. Its logarithmic derivative at one
is therefore $\ell(w_I)$. The nonzero $P_{\rho,1}$ is a
monomial times a positive integer, proving the formula.
All extensions can be listed by finite search, since
$d\ell(\mathbf v)=2k(\ell(w_I)-\ell(w_J))$ and braid
equality at fixed positive length is reachability by the
defining relations.
\end{proof}

More generally, whenever $B_\theta(Z;1)>0$ and
$P_{\rho,\theta}(1)>0$, both factors of that summand are
monomials for any such extension. Indeed, the extended
quotient itself satisfies disjointness and the sum in
\eqref{eq:extension-positive} has nonnegative coefficients.
The outer degree is the total degree minus the inner degree.
Thus two extensions detecting the same coefficient give the
same difference whenever $\rho$ occurs with that coefficient. The following
construction includes all unipotent labels, even those absent
from the chosen inner variety.

\begin{example}[A proper extension in rank two]
Let $G=\mathrm{GL}_3$, with split Frobenius, $I=\{s_1\}$, and
$\mathbf b=\Pi_I$. There is an extension with $J=\varnothing$
and $\mathbf v=\underline{s_1}^{\,2}$, so that
$\mathbf v\mathbf b=\underline{w_0}^{\,2}$. The Weyl image of
$\mathbf b$ is one. The virtual character of the parabolic
quotient is the permutation character on rational planes, since
by \cite[Corollary~7.32]{DM} the multiplicities are the dimensions
of $W_I$-invariants in the three simple $S_3$-modules. These are
$1,1,0$ in the order $(3),(2,1),(1,1,1)$.
In the full twist the degrees are $4N-2A_\rho$ by
\cite[Theorem~4.2]{BDR}, where $N=3$. The generic degrees of the
first two constituents are $1$ and $q^2+q$, the latter also
obtained by removing the constants from functions on rational
planes. The inner trivial constituent has degree four. Thus the
calculation gives
\[
 \begin{array}{c|c|c|c}
 \rho & \text{degree in the full twist}&
            \mathscr A_\rho(z)& \text{degree on }X\\ \hline
 (3)&12&z^8(1+z^2)&8\\
 (2,1)&8&z^4(1+z^2)&4\\
 (1,1,1)&6&0&\text{absent}
 \end{array}
\]
In particular the derivative formula subtracts one in each
of the two nonzero rows, as required for the initial projective
line of refinements.
\end{example}

\begin{proposition}[Permutation coefficients]\label{prop:permutation-coeff}
For a subset $J\subseteq I$ stable under $\psi=b\phi|_I$
put $P_{I,J}=M\cap P_J$ and let $\mathscr U_J$ be the
complete-flag gallery with a closed $J$-step followed by
the open word $\mathbf b$. Then
\begin{equation}\label{eq:permutation-coeff}
 D_{\rho,J}(z):=
 \frac{\mathcal N_\rho(\mathscr U_J,1;z)}
      {\sum_{x\in W_J}z^{2\ell(x)}}=
 \sum_{\theta\in\operatorname{Irr} M}
     \dim V_\theta^{P_{I,J}} P_{\rho,\theta}(z).
\end{equation}
In particular, if $\theta$ is a linear combination of the
permutation characters on $M/P_{I,J}$, the same linear
combination of the $D_{\rho,J}$ gives $P_{\rho,\theta}$.
\end{proposition}
\begin{proof}
Transport $J$ along the simple factors of the ribbon.
The factors preserve the required positive roots and retain
minimal length for the smaller parabolics, and the final type
is $\phi J$. By \cite[Proposition~7.19(ii)]{DM} applied to
the identity inner ribbon, the quotient for this smaller
type is $Y\times_M (M/P_{I,J})$. Indeed the rational partial
flags for $F_I$ form this finite transitive set by Lang's
theorem for the parabolic. Apply \eqref{eq:coarse-polynomial}
at type $J$ and decompose the permutation representation
by Frobenius reciprocity.
\end{proof}

\begin{example}
Continue the $\mathrm{GL}_3$ example. The permutation
character at $J=\varnothing$ is $1+\mathrm{St}_2$, where
$\mathrm{St}_2$ denotes Steinberg on the $\mathrm{GL}_2$
factor and the trivial character on the torus. The inner
full twist on that factor contributes $z^4$ for $1$ and
$z^2$ for $\mathrm{St}_2$ by \cite[Theorem~4.2]{BDR}.
The ambient full twist $\mathbf v\mathbf b$ has multiplicity polynomials
$z^{12},2z^8,z^6$ in the order of the table, since the
unshifted multiplicities are the three Weyl group dimensions.
Thus \eqref{eq:extension-positive} gives
\[
 (P_{\rho,\mathrm{St}_2})_\rho
 =z^{-2}\bigl((z^{12},2z^8,z^6)-z^4(z^8,z^4,0)\bigr)
 =(0,z^6,z^4).
\]
Equivalently this is $(D_{\rho,\varnothing}-D_{\rho,I})_\rho$.
In particular $(2,1)$ occurs for both coefficients, in
degrees four and six. This is an extendable ribbon, so the
orbit separation for a non-extendable ribbon does not apply.
\end{example}

\begin{example}[A coefficient missing from the inner variety]
In split $\mathrm{GL}_7$ let $I=\{s_3,s_4,s_5\}$ and write
the indices of simple braid generators in their order of
multiplication. Take
\[
      \mathbf b=1234565432,\qquad \mathbf v=3454.
\]
These are the successive elementary $3$-inductions of
\cite[\S1.2]{DudasA}. In particular
$\mathbf b^3=\Pi_I$ and
$(\mathbf v\mathbf b)^3=\underline{w_0}^{\,2}$.
The inner word gives $X_{3,3}$ in Dudas's notation.
Its constituents on the $\mathrm{GL}_4$ factor are the
partitions obtained by adding a rim hook of three boxes to $(1)$, namely
$(4),(2,2),(1^4)$. Indeed this holds for the virtual
character by \cite[\S1.1]{DudasA}, and disjointness rules
out cancellation.

Take $\theta=(3,1)$ on that factor, trivial on the torus.
It is missing from this list. The permutation module on
rational lines in dimension four is the sum of the trivial
module and $V_\theta$. Thus Proposition~\ref{prop:permutation-coeff}
gives
\[
  P_{\rho,\theta}=D_{\rho,\{s_4,s_5\}}-D_{\rho,I}.
\]
For comparison, apply \eqref{eq:elementary-hook} to the outer
word $X_{6,3}$. With $r=5$ and $\mu=(3,1)$ we obtain
$X_\mu=\{0,1,2,4,7\}$. The possible moves $x\mapsto x+3$
have $x=0,2,7$. This gives the three nonzero differences
\[
 \begin{array}{c|ccc}
 \rho &(3,1^4)&(3,2,2)&(6,1)\\ \hline
 P_{\rho,\theta}(z)&z^{10}&z^{11}&z^{18}.
 \end{array}
\]
\end{example}

\section{A transfer rule on boundaries}\label{subsec:transfer}

Let $V$ be smooth projective, all its nonempty connected
components of the same dimension $n$, and let
$D=\bigcup_iD_i$ be a simple normal crossings divisor, with
smooth ordered members no two of which share an irreducible
component. Write $V^\circ=V\setminus D$.
Let $T$ be smooth projective with every nonempty connected
component also of dimension $n$. For a simple normal crossings
divisor $E$ on $T$ write
$E=\bigcup_r E_r$ with irreducible ordered members. Suppose that
$p,q:T\to V$ satisfy
\[
              p^{-1}(D)_{\rm red}=q^{-1}(D)_{\rm red}=E.
\]
The restrictions $p^\circ,q^\circ$ are proper. Choose, for every
$r$, an index $f(r)$ such that $p(E_r)\subset D_{f(r)}$, and put
\[
        m_{ri}=\operatorname{ord}_{E_r}(q^*D_i).
\]
For $|A|=|B|=|J|=a$ set $\epsilon(J,A)=0$ unless $f:J\to A$
is a bijection, when it is the sign of that bijection in increasing
orders. Write $E_J=\bigcap_{r\in J}E_r$ with $E_\varnothing=T$.

\begin{lemma}[Transfer on a row]\label{lem:transfer-row}
On the alternating restriction row of degree $j$ for $V^\circ$,
the correspondence
$(q^\circ)_*(p^\circ)^*$ on compactly supported cohomology is
represented, from $A$ to $B$, by the cycle
\begin{equation}\label{eq:transfer-cycle}
 \sum_{|J|=a}\epsilon(J,A)\det(m_{ri})_{r\in J,i\in B}
           (p,q)_*[E_J]\quad\text{on }D_A\times D_B .
\end{equation}
Omit zero coefficients and use determinant one at size zero.
These maps commute with the row differential and induce the
stated action on the associated graded of cohomology.
\end{lemma}

\begin{proof}
For compactly supported pullback use the alternating resolution
of extension by zero. The map from the summand $D_A$ to $E_J$
is the pullback along $p|_{E_J}$ times $\epsilon(J,A)$. Indeed
it is the map of alternating cochains defined by the vertex
map $f$, with repeated indices giving zero. The two deletions
at a repeated index cancel, proving commutation with the
differential. In degree zero this is ordinary pullback, and
on the complement it lifts the canonical identity on the
constant sheaf. Thus it computes $(p^\circ)^*$.

To compute proper pushforward on the same resolution, dualize
ordinary pullback. We detail the comparison of filtrations.
Let $j_V:V^\circ\hookrightarrow V$ be the open immersion and
$i_B:D_B\hookrightarrow V$ the closed immersion.
Use normalized Verdier duality
$\mathbb D_V(-)[-2n](-n)$, so the dual of the constant sheaf on
$V$ is constant. The piece in column $a$ of the alternating
resolution is $\bigoplus_{|B|=a}i_{B,*}K[-a]$. After duality it
is $\bigoplus_{|B|=a}i_{B,*}K(-a)[-a]$, by smooth duality on
$D_B$. More precisely, if $L$ denotes the alternating resolution
and $F^a L$ consists of columns $\ge a$, the increasing dual
filtration has terms
\[
       \mathbb D_V(L/F^{a+1}L)[-2n](-n).
\]
Its successive pieces have cohomology only in degrees $a$,
in increasing order. The map from the term indexed by $a$
to the total dual induces isomorphisms of cohomology sheaves
through degree $a$, and its source has no higher cohomology
sheaves. This follows by induction using the single degree
of each graded column. Hence this is functorially the
truncation filtration of $Rj_{V,*}K$. Ordinary pullback is induced by
$q^*Rj_{V,*}K\to Rj_{T,*}K$ for the two open immersions.
Since $q^*$ is exact on sheaves, this is a map of truncation
filtrations. Proper adjunction gives maps to the direct images
of the filtered terms. Dualizing gives the filtered pushforward
on the compactly supported resolutions. This order of operations
requires no commutation of truncation with proper direct image.

Locally the summand at $B$ in $R^a j_{V,*}K(a)$ is generated by
the ordered product of the Kummer classes of local equations of
the members in $B$. See \cite[Theorem~7.2(a),(b)]{Illusie},
first with finite coefficients and then in the $\ell$-adic
limit. Indeed a single coordinate divisor gives
this statement by the localization sequence and the residue of
a uniformizer. In \'etale coordinates the alternating resolution
is the tensor product of the one-coordinate resolutions.
External product and duality give the ordered products above
and the sign of a permutation of the coordinates. This
identification is independent of the choices of local equations
since a unit has zero Kummer class on a strictly local scheme
for coefficients prime to the characteristic. Equivalently,
the normalization of the ordered product can differ in these
two descriptions by one sign depending only on $n,a$.
It cancels between the two varieties of equal dimension.

At a geometric point of $T$ the pullback of a local equation
of $D_i$ is a unit times the product of local equations of
$E_r$ to the powers $m_{ri}$. Thus on ordinary cohomology the
map of truncation filtrations on the $a$th piece is the
pullback $D_B\leftarrow E_J$ multiplied by
$\det(m_{ri})_{r\in J,i\in B}$. This follows by taking the
ordered exterior product of the degree-one calculation.
For nonzero determinant $q(E_J)\subseteq D_B$.
Poincar\'e duality makes its dual the proper pushforward along
$q|_{E_J}$ with the same coefficient, on the compactly supported
resolution. Composing with the first pullback and using the
projection formula proves \eqref{eq:transfer-cycle}. Descent of
all data to a common finite field and purity identify row
homology with the graded pieces, as in Lemma~\ref{lem:det-degree}.
\end{proof}

We give a version of Lemma~\ref{lem:transfer-row} for proper
maps $p_0,q_0:T_0\to V^\circ$, where $T_0$ is smooth,
quasi-projective and of pure dimension $n$. The calculation
uses successive normalizations. Work on each irreducible
component of $T_0$ separately and add the results. Let $C$
be the normalization of the closure of the graph of $(p_0,q_0)$
in a projective compactification of the component times
$V\times V$, with projections $p,q:C\to V$. The inverse image
of $V^\circ$ under either projection is the given component.
Indeed the graph is closed over either open factor by properness
over that factor and separatedness of the others, and the
component is normal.

For $|A|=|B|=a$ write $A=\{i_1>\cdots>i_a\}$. Form the chains
\[
 \gamma:\qquad C=C_0\longleftarrow C_1
       \longleftarrow\cdots\longleftarrow C_a
\]
in which $C_j$ is the normalization of a prime divisor $H_j$
of $C_{j-1}$, subject to
\begin{equation}\label{eq:decreasing-chain}
  \min\{i:p(C_j)\subset D_i\}=i_j,\qquad q(C_a)\subset D_B .
\end{equation}
Here $p,q$ on a term of the chain denote the composite maps.
At each step list the divisorial components of the pullback of
$D_{i_j}$ and retain those satisfying the minimum condition.
This is a finite list since $p(C_{j-1})$ is not contained in
$D_{i_j}$. The last condition is imposed at the end.

In the discrete valuation ring of $H_j$ on $C_{j-1}$ choose a
uniformizer $\pi_j$. For a nonzero rational function $g$ on $C$
put $g_0=g$ and successively set
\[
 v_j(g)=\operatorname{ord}_{H_j}(g_{j-1}),\qquad
 g_j=\operatorname{res}_{H_j}
               \bigl(g_{j-1}\pi_j^{-v_j(g)}\bigr)\in \Bbbk(C_j)^\times ,
\]
where $\Bbbk=\overline{\mathbb F}_p$ and the residue is taken in the
function field of $H_j$. At the generic point of $q(C_a)$
take local equations $t_b$ for $D_b$, $b\in B$, and put
\[
 M_{\gamma,B}=\bigl(v_j(q^*t_b)\bigr)_{1\le j\le a,\ b\in B},
\]
with columns in increasing order. Replacing a local equation
by a unit multiple has no effect, since the unit stays a unit
at the successive generic points. Replacing $\pi_j$ by
$u\pi_j$ changes $g_j$ by a factor
$\bar u^{-v_j(g)}$. The subsequent orders are additive on
products, so this adds multiples of row $j$ to later rows.
In particular the determinant is independent of these choices.

\begin{proposition}\label{prop:transfer-chains}
The action of $(q_0)_*p_0^*$ on the associated graded is given
on the alternating restriction rows, from $A$ to $B$, by
\begin{equation}\label{eq:transfer-chains}
   (-1)^{a(a-1)/2}\sum_\gamma
       \det M_{\gamma,B}\,(p,q)_*[C_a]
       \qquad\text{on }D_A\times D_B .
\end{equation}
These maps commute with the row differential. The empty chain
contributes $(p,q)_*[C]$.
\end{proposition}

\begin{proof}
First suppose $C$ smooth with reduced boundary a simple normal
crossings divisor $E$. In Lemma~\ref{lem:transfer-row} choose
$f(r)$ to be the least $i$ with $p(E_r)\subset D_i$. Each chain
is obtained by intersecting successively with members $E_{r_j}$
having $f(r_j)=i_j$, taking a component each time. Indeed no
previous member lies over $D_{i_j}$, and at the generic point
of a component of the new intersection only the chosen members
pass through the point. The minimum in
\eqref{eq:decreasing-chain} is therefore the new value of $f$.
Conversely a component of a contributing $E_J$ determines a
unique such chain by ordering its members by decreasing $f$.
The intermediate components are unique since each intersection
is smooth.

At the generic point of the last component, take the local
equations of the chosen members as successive uniformizers
by restriction. Each $q^*t_b$ is a unit times their product
to the powers $m_{r_jb}$. This holds separately for each
$b\in B$ even when the image lies in further target divisors.
Thus $M_{\gamma,B}$ has rows $(m_{r_jb})_{b\in B}$. Reordering
from increasing $r$ to decreasing $f$ has sign
$(-1)^{a(a-1)/2}\epsilon(J,A)$. This proves the formula in
this case, including vanishing of the determinant when some
required target divisor misses the generic image.

We compare the cycle in \eqref{eq:transfer-chains} on $C$ with
the same construction on a normal projective variety $C'$
mapping properly and dominantly to $C$ with generic degree
$e$. We claim that the latter cycle is $e$ times the former.
For an upstairs chain write $S_j$ for the image of $C'_j$ in
$C$. At each step $S_j$ lies in $p^{-1}D_{i_j}$ and
$S_{j-1}$ does not. Hence the dimension drops by at least
one at each step. If any drop exceeds one, the final image
has dimension less than $n-a$ and its pushforward is zero.

Otherwise the chain induces a unique chain downstairs.
Inductively take $H_j$ to be the image of $H'_j$ in $C_{j-1}$.
It is a prime divisor since $C_{j-1}\to C$ is finite onto its
image and $\dim S_j=n-j$. Normality gives a unique lift
$C'_j\to C_j$, again proper, dominant and generically finite.
Conversely the lifts of a fixed chain are obtained at each step
by taking all prime divisors above $H_j$ dominating it, then
normalizing. Both conditions in \eqref{eq:decreasing-chain}
are preserved because the images agree.

Write $d_j=[\Bbbk(C'_j):\Bbbk(C_j)]$, with $d_0=e$, and let $e_j$ be
the ramification index at $H'_j$ over $H_j$. For each fixed
partial lift through stage $j-1$ one has
\[
             \sum_{H'_j\ {\rm over}\ H_j}e_jd_j=d_{j-1}.
\]
Indeed $C'_{j-1}\to C_{j-1}$ is finite near the generic point
of $H_j$. A positive-dimensional fibre there would have
closure of dimension at least $\dim C'_{j-1}$ in a proper
closed subset. Properness then gives finiteness near that
point. Over the local discrete valuation ring the finite
algebra is torsion-free of rank $d_{j-1}$, hence free.
The length of its special fibre over the residue field gives
the displayed equality, including inseparable degrees.

At this step write the image of $\pi_j$ as
$u_j(\pi'_j)^{e_j}$ with $u_j$ a unit. For a downstairs
function of order $v$ the upstairs order is $e_jv$, and
after removing that power of $\pi'_j$ the residue is the
pullback of the downstairs residue times $\bar u_j^v$.
By induction the upstairs order matrix is the downstairs
matrix multiplied on the left by a lower triangular matrix
with diagonal $e_1,\ldots,e_a$. Indeed the last unit factor
contributes to all later orders by multiples of the current
downstairs order. The determinant is multiplied by
$\prod_j e_j$ and the final cycle by $d_a$. Summing over
lifts gives the claimed factor $e$.

Apply this comparison to a smooth projective alteration of
$C$ with reduced inverse image of the boundary a simple normal
crossings divisor \cite[Theorem~4.1 and Remark~4.2]{deJong}.
On the open part its map $h$ satisfies $h_*h^*=e$ by the
projection formula for the fundamental cycle. Lemma~\ref{lem:transfer-row}
therefore gives the asserted action and commutation after
division by $e$.
\end{proof}

The calculation in \eqref{eq:transfer-chains} requires only
polynomial operations on affine charts over
$\overline{\mathbb F}_p$. Normalization is finite and can be
computed by \cite[Algorithm~3 and Remark~4.6]{GLS}.
For a prime divisor with ideal $\mathfrak p$, a nonzero
regular function $g$ has order at least $s$ exactly when
$(\mathfrak p^s:g)\not\subseteq\mathfrak p$, by localization.
One of the generators of $\mathfrak p$ has order one.
For a fraction subtract the two orders. To take the residue
of a unit $x/y$ at $\mathfrak p$, find
$c\in((y):x)\setminus\mathfrak p$ and reduce $(cx/y)/c$
modulo $\mathfrak p$. Such $c$ exists by membership in the
local ring. Images are obtained by elimination, and cycle
pushforward uses zero for a drop of dimension and otherwise
the vector space dimension of the generic fibre algebra over the
image function field, including the inseparable degree.

For the computation one can use the closure $Z$ of the image
of the pair $(p_0,q_0)$ in $V\times V$ directly. If $\dim Z<n$,
the strictly decreasing minima force the dimension of
$(p,q)(C_j)$ to drop at each step. All final cycles therefore
push to zero. If $\dim Z=n$, take the normalization $Z^\nu$,
compute the right side of \eqref{eq:transfer-chains} on it,
and multiply by $[\Bbbk(T_0):\Bbbk(Z)]$ on each
component. Indeed the graph normalization maps properly and
dominantly to $Z^\nu$, and the degree comparison in the proof
applies to this map. Smoothness of the open part of $Z^\nu$
is not needed for that comparison.

To make explicit how to obtain irreducible components over
$\overline{\mathbb F}_p$, one may also enumerate finite lists
of rational maps from absolutely irreducible hypersurfaces on
specified nonempty opens. Test irreducibility by excluding
solutions for factorizations of bounded degrees. Find the
irreducible image closures by elimination, check equality of
their union with the given reduced set by the Nullstellensatz
and discard redundant images. Such a list exists by a
separating transcendence basis over a perfect field and the
primitive element theorem \cite[Tags 05DU and 030Q]{Stacks}.

\begin{example}[A negative order on the second divisor]
Take $V=(\mathbb P^1)^2$, with open torus, and let $D_1,D_2$
be the coordinate zero divisors, followed by the divisors at
infinity. On the torus with coordinates $(w,y)$ take
$p_0=(w^d/y,y)$ and $q_0=(w,y)$ for $d>1$. Both maps are
finite. The closure of the pair image in the affine chart
is $w^d=xy$. This surface is normal, being a hypersurface
regular in codimension one. For $A=B=\{1,2\}$ the first
divisor is $y=w=0$. Its uniformizer is $w$ since $x$ is
a unit at its generic point. The target equations $w,y$
give orders $1,d$ and residues $1,x^{-1}$. Taking $x=0$
on the normalized line gives the next orders $0,-1$.
Thus the coefficient is
\[
          -\det\begin{pmatrix}1&d\\0&-1\end{pmatrix}=1 .
\]
This calculation is unchanged if $d$ is the characteristic.
\end{example}

\begin{example}[An image on three boundary components]
Take $V=(\mathbb P^1)^3$ with open torus, let $p_0$ be the
identity and let
$q_0(x,y,z)=(x^2y,xy^3,xz^2)$. This is a finite torus map
of degree ten. Over the source chart $\mathbb A^3$ the graph
is already smooth. Order the zero divisors by $x,y,z$, followed
by the divisors at infinity. The face $x=y=0$ maps by $q$ to
the triple intersection. The chain first takes $y=0$ and then
$x=0$ on that divisor. Its order matrix for the three zero
divisors is
\[
   \begin{pmatrix}1&3&0\\2&1&1\end{pmatrix}.
\]
For the target pairs $(1,2),(1,3),(2,3)$, the coefficients of
the image cycle in \eqref{eq:transfer-chains} are respectively
$5,-1,-3$, including the sign from reversing two rows.

These are the contributions of the indicated chain. To compute
the whole block $A=B=\{1,2\}$ put $t=xz^2$ on the target.
Where $z$ is finite the curve is $\mathbb P^1_z\times\{0\}$
after closure. The coefficient is
$-\det\left(\begin{smallmatrix}1&3\\2&1\end{smallmatrix}\right)=5$.
At the other end use $u=1/z$ and take $t$ finite. The graph
closure in this chart is smooth with parameters $u,y,t$,
since
\[
       x=tu^2,\qquad q_1=t^2u^4y,\qquad q_2=tu^2y^3 .
\]
The chain $y=0$ followed by $u=0$ has successive minimum
source indices $2,1$. The coordinate $t$ is now free.
Its contribution is
$-\det\left(\begin{smallmatrix}1&3\\4&2\end{smallmatrix}\right)=10$.
These are all contributions. On the source face with $z$
finite one must have $t=0$, so there are only the two possible
curve images. The generic point of each lies in one of the two
smooth charts. The first prime divisor there must be $y=0$
and the second dominating branch is unique with degree one.
Images of smaller dimension push forward to zero. The block is
therefore
\[
 5[\mathbb P^1_z\times\{0\}]
       +10[\{\infty\}\times\mathbb P^1_t].
\]
It acts by $10$ on $H^0$ and by $5$ on $H^2$. This is a block
of the row map, before taking homology.

The same two charts determine this block for
$(x^a y^b,x^c y^d,xz^r)$ for positive integers $a,b,c,d,r$
with $ad-bc\ne0$.
The first row of orders is $(b,d)$ in both charts, and the
second is $(a,c)$ at finite $z$ and $(ra,rc)$ at infinity
because $x=tu^r$. Thus the two coefficients are $ad-bc$ and
$r(ad-bc)$, respectively. The latter includes the full
multiplicity also when the characteristic divides $r$.

\end{example}

\section{Every unipotent coefficient}\label{sec:projector}

Choose a closed simple gallery $Q_\theta$ in $L_I$ for the
endomorphism $\dot b F$ with
\[
       B_\theta(z)=\sum_s z^s
       \dim\operatorname{Hom}_M(V_\theta,H^s(Q_\theta,K))
       \ne0 .
\]
This choice and the polynomial are obtained by the preceding
closed-gallery matrices with $\Gamma$ replaced by $M$. It
suffices to try words of length at most $\ell(w_I)$. Indeed $\theta$
is unipotent, so it has nonzero alternating multiplicity on
some ordinary Deligne--Lusztig variety of $L_I$. A reduced
expression has length at most $\ell(w_I)$. If all the closed subwords
had zero $\theta$-part, the alternating restriction resolution
would force the open part to vanish as well.

Put $U_\theta=Y\times_M Q_\theta$. By
\cite[Lemma~2.1]{ZThreeA} this is the mixed gallery
with the chosen closed Levi word followed by the open word
$\mathbf b$. Here every prefix flag is a complete flag in
the Levi. In the notation of the lemma all $J_t$ are empty.

Let $\pi:Y\times Q_\theta\to U_\theta$ be the finite quotient.
It is the base change of the finite \'etale $M$-torsor
$Y\to X$. Its source is smooth of the same pure dimension
as $U_\theta$, and the two maps below are proper.
For each $m\in M$ apply the transfer rule with
\[
 T_0=Y\times Q_\theta,\qquad p_0=\pi,\qquad
 q_0=\pi\circ(1\times m).
\]
Use the sum of the resulting cycles with coefficients
\begin{equation}\label{eq:projector-coeff}
           \frac{\dim V_\theta}{|M|^2}\chi_\theta(m^{-1}).
\end{equation}
Average the sum over the diagonal $\Gamma$-action on both
factors of the closed products and denote the resulting
matrices by $P_a^\theta$. Thus all the matrices are in the
same invariant cycle lists used in \eqref{eq:det-degree}.
One may take just one pair per conjugacy class, with its
coefficient multiplied by the class size. Indeed the deck
transformation $(y,c)\mapsto(yh^{-1},hc)$ fixes $\pi$ and
replaces the second map by $\pi\circ(1\times h^{-1}mh)$.
These maps give the same pair image with the same degrees
after summing over components.

\begin{theorem}[All actual degrees]\label{thm:all-det-degrees}
For every positive parabolic ribbon and every unipotent $\theta$,
the multiplicity polynomial is the exact quotient
\[
 \boxed{\displaystyle
 P_{\rho,\theta}(z)=
 \frac{\mathcal N_\rho(U_\theta,P^\theta;z)}{B_\theta(z)}.}
\]
In particular the required set of degrees is the set of exponents
with positive coefficient in the indicated exact polynomial
division. Whenever the nonzero multiplicity polynomial is
concentrated in one degree, that degree is
\[
  \frac{\mathcal N_\rho'(U_\theta,P^\theta;1)}
       {\mathcal N_\rho(U_\theta,P^\theta;1)}
       -\frac{B_\theta'(1)}{B_\theta(1)},
\]
where the derivative is in $z$.
\end{theorem}

\begin{proof}
The quotient identifies its cohomology by pullback with the
invariants for the action $(y,c)\mapsto(ym^{-1},mc)$.
In characteristic zero these identify with the balanced tensor
product $H_c^*(Y)\otimes_{KM}H^*(Q_\theta)$. On the second
factor the operator
$e_\theta=(\dim V_\theta/|M|)\sum_m\chi_\theta(m^{-1})m$
is a central idempotent and preserves the invariant subspace.
On the quotient its action is
\[
       |M|^{-1}\pi_*(1\otimes e_\theta)\pi^* .
\]
This is exactly the sum \eqref{eq:projector-coeff}, since the
action of an automorphism on cohomology by inverse pullback
is its proper pushforward. By Proposition~\ref{prop:transfer-chains} its action on graded pieces is
given by the proposed matrices. Averaging changes no such
action since the quotient operator commutes with $\Gamma$.
The maps on row terms need only induce an idempotent on
homology, which is why the block rank in
\eqref{eq:det-degree} was used. The isotypic decomposition of
the second factor identifies the image with
\[
  \left(H_c^*(Y)\otimes_{KM}V_\theta\right)
         \otimes_K\operatorname{Hom}_M(V_\theta,H^*(Q_\theta)).
\]
Taking the $\rho$-multiplicity polynomial and applying
Lemma~\ref{lem:det-degree} proves the identity and both
assertions about degrees.
\end{proof}

\begin{corollary}[Keeping both gradings]\label{cor:both-gradings}
In \eqref{eq:det-degree} replace $z^{a+j}$ by $z^{a+j}t^{j/2}$
and denote the result by $\mathcal N_\rho(U,P;z,t)$.
For the coefficient convention of this section the polynomial
counting actual degrees and half-weights is
\[
       P_{\rho,\theta}(z,t)=
          \frac{\mathcal N_\rho(U_\theta,P^\theta;z,t)}
                         {B_\theta(zt^{1/2})}.
\]
All its coefficients are independent of $\ell$ under the
identification of ordinary characters over the algebraic numbers.
They are unchanged by simultaneous Galois conjugation of
$\rho,\theta$.
\end{corollary}
\begin{proof}
In Lemma~\ref{lem:det-degree} the term in column $a$ of row $j$
has total degree $a+j$ and weight $j$. The image under the
idempotent splits as in Theorem~\ref{thm:all-det-degrees}
with the action of a common split power
$F^n|_{L_I}=F_I^n$ and trivial action on the coefficient
spaces. Since the closed Levi gallery is smooth projective, its factor
contributes weight equal to degree. This gives the exact
division with both variables.

The algebra of correspondence matrices, its action by left
multiplication, the restrictions and the individual transfer
cycles before character projection are all defined over
$\mathbb Q$ by the intersection formulas. The sum of the
spectral idempotents of $\Phi$ of a given weight is rational.
Indeed purity gives the same absolute value in every embedding
for each of its eigenvalues. Thus the sum is Galois stable.
All further coefficients come from the two ordinary character
tables. Scalar extension does not alter the ranks, and
simultaneous Galois conjugation sends the entire calculation to
that for the conjugate labels. For each candidate closed
Levi word this argument already applies to $B_\theta$ by
the closed-gallery matrices. Thus the same detecting word
can be used for all the conjugates and all $\ell$.
\end{proof}

\begin{example}[A nonconstant divisor in the formula]\label{ex:gl4-div}
Take $G=\mathrm{GL}_4$ split, $I=\{s_1,s_2\}$ and the identity
outer ribbon. Then $M=\mathrm{GL}_3(q)\times\mathrm{GL}_1(q)$.
Let $\theta=(2,1)\boxtimes 1$ and take the closed inner step
$\bar s_1$. A flag consists of a rational plane in three
dimensions and an arbitrary geometric line in that plane.
Thus $Q_\theta$ is a disjoint union of $r=q^2+q+1$ projective
lines. In degrees zero and two, up to Tate twist, the module is
the permutation module on the planes, namely $1\oplus V_\theta$
by Young's rule. In particular $B_\theta(z)=1+z^2$.

The outer quotient consists of the rational three-spaces in
four dimensions. In each fibre the sum over the $|M|$ frames
in \eqref{eq:projector-coeff} cancels one of the two factors
$|M|$ in the denominator, since the character is invariant
under conjugation. In both rows the central idempotent is
\[
                  e_\theta=I_r-r^{-1}\mathbf J_r
\]
with $\mathbf J_r$ the all-ones matrix. Indeed the constant
line affords the trivial character. The balanced tensor with
$K[\Gamma/U_I^F]$ is ordinary parabolic induction. Adding one
box to $(2,1)$ gives three shapes, each once. Thus
\[
 \mathcal N_\rho(U_\theta,P^\theta;z)=
 \begin{cases}
   1+z^2&\rho=(3,1),(2,2),(2,1,1),\\
   0&\text{otherwise},
 \end{cases}
 \qquad
 P_{\rho,\theta}(z)=
     \frac{\mathcal N_\rho(U_\theta,P^\theta;z)}{1+z^2}.
\]
For $q=2$ the three dimensions by the hook formula are
$14,20,56$, with sum $90=15\cdot6$. The two factors on
the right are the parabolic index and $\dim V_\theta$.
\end{example}

\begin{example}[An inner cuspidal label]\label{ex:so7}
Let $q$ be odd and $\Gamma=\mathrm{SO}_7(q)$ split. Take the
identity outer ribbon and the parabolic $P$ stabilizing an
isotropic line $\ell_0$. Then
$M\simeq\mathrm{GL}_1(q)\times\mathrm{SO}_5(q)$. Take
$\theta=1\boxtimes\chi$, with $\chi$ the cuspidal unipotent
character of the split group of type $B_2$. Cuspidality means
that its invariants under the unipotent radical of any proper
rational parabolic are zero. Since $\chi$ is also nontrivial,
all the coefficients of $P_{\rho,\theta}$ on the right of
\eqref{eq:permutation-coeff} vanish.

Use the inner word $\bar s\bar r$ for the two distinct
simple reflections of $B_2$. For clarity, put $u=h^2t$.
In \cite[Lemma~4.3.2(iv)]{DMR} the $\chi$-coefficient is
one half of the trace in the two-dimensional Hecke
representation minus one half of the sum of the two mixed
linear traces. These have eigenvalues $-1,u$ in the two
possible orders on the generators.
Each linear trace on $(1+T_s)(1+T_r)$ is zero.
The two-dimensional matrices of $1+T_s,1+T_r$ may be
written, after conjugating by $\operatorname{diag}(\sqrt2,1)$, as
\[
  \begin{pmatrix}0&0\\ \sqrt{u}&1+u\end{pmatrix},\qquad
  \begin{pmatrix}1+u&2\sqrt{u}\\0&0\end{pmatrix}.
\]
The trace of their product is $2u$. Hence $B_\theta(z)=z^2$.

We first count the constituents by the Mackey formula. Inflate $\theta$
to $P$. The $P$-orbits of isotropic lines consist of $\ell_0$,
the other lines perpendicular to it, and the lines not
perpendicular to it. This follows from Witt extension, since
one can adjust the determinant using a reflection in a
nonisotropic vector perpendicular to the prescribed span.
For $\ell_0$ the intertwining dimension is one. In the
nonorthogonal case the lines span a hyperbolic plane and
the common stabilizer is its Levi subgroup. Swapping the
lines and taking minus the identity on the five-dimensional
complement has determinant one and preserves the coefficient.
This gives a second contribution of one.

In the orthogonal case choose a hyperbolic plane containing
$\ell_0$ with the other line $\ell_1$ in its five-dimensional
complement. In this complement take the unipotent radical
of the stabilizer of $\ell_1$, acting trivially on the
hyperbolic plane. It acts trivially on $\ell_1$ and on
$\ell_1^\perp/\ell_1$, so it belongs to the unipotent
radical for the second line in the full group. Thus it acts
trivially on the second coefficient and has no invariants
on the first. This contribution is zero. The endomorphism
dimension of the induced module is two. Hence it has
two distinct simple constituents of multiplicity one,
each with numerator $z^2$ and quotient one.

The ordinary branching rule in \cite[\S\S2.5, 4.4]{ZDegrees}
identifies both constituents. Shift the cuspidal symbol
$(\{0,1,2\},\varnothing)$ once to
$(\{0,1,2,3\},\{0\})$. Raising one entry by one in its
own row allows only $3\mapsto4$ in the first row or
$0\mapsto1$ in the second. The reduced symbols are
\[
 (\{0,1,3\},\varnothing),\qquad
 (\{0,1,2,3\},\{1\}),
\]
respectively. They correspond to $((1),\varnothing)$ and
$(\varnothing,(1))$ in the rank-two cuspidal series.
\end{example}

\begin{example}[A periodic application]\label{ex:periodic-cusp}
In split $\mathrm{SO}_{11}(q)$ with $q$ odd take the signed
three-cycle $e_1\mapsto e_2\mapsto e_3\mapsto-e_1$ fixing
the last two coordinates and take $I$ of type $B_2$ on these
last coordinates. By \cite[Example~10.8]{ZThreeB}
its positive lift gives a non-extendable ribbon with
$(d,k)=(6,1)$. The coefficient trivial on the torus and
cuspidal unipotent on the $B_2$ factor is self-dual and
has six different constituents, each once. All six are
missed by the permutation tests for this coefficient.
The preceding inner word gives $B_\theta(z)=z^2$ here as
well.
For the principal-series bipartitions
$\rho_x=(1^{5-x},(x))$, $0\le x\le5$, with zero parts
omitted, the compact degrees and weights are
$(7+x,2+2x)$ by \cite[Theorem~4.1 and \S4.4]{ZDegrees}
as applied in \cite[Example~10.8]{ZThreeB}. Thus
Theorem~\ref{thm:all-det-degrees} gives
\[
 \mathcal N_{\rho_x}(U_\theta,P^\theta;z)=z^{9+x},
 \qquad P_{\rho_x,\theta}(z)=z^{7+x}.
\]
By Corollary~\ref{cor:both-gradings}, the two-variable
numerator is $z^{9+x}t^{2+x}$, since
the inner line has weight two. Division by $z^2t$ recovers
$z^{7+x}t^{1+x}$. All other numerators vanish.
\end{example}

\begin{corollary}\label{cor:scalar-arbitrary}
For every positive parabolic ribbon and every unipotent
coefficient, a sufficiently divisible split power $F^n$ acts
on the weight-$j$ subspace of each cohomology group of the
relative multiplicity complex as the scalar $q^{nj/2}$.
In particular the action of a split power preserving the
coefficient and commuting with the two finite group actions
is semisimple.
\end{corollary}
\begin{proof}
We use the argument of \cite[Theorem~5.1 and \S12]{ZConcentration}.
On the first page of the alternating resolution of a mixed
gallery, choose a split power defining all pair strata
in the calculation of $\mathcal E_K$. Its action commutes
with that algebra and with $\Gamma$, so it is scalar on
each isotypic summand of a fixed cohomological degree of
the closed terms. Stratification into ordinary open
galleries and \cite[Corollary~3.3.4(i)]{DMR} show that the
scalars in row $j$ are $q^{nj/2}$ times roots of unity.
After a further common power they are all $q^{nj/2}$ with
the new exponent $n$. In a fixed total degree there is only
one column with row $j$. Thus the same scalar acts on the
weight-$j$ subspace of the abutment. Distinct weights have
disjoint spectra, so there is no extension between them as
Frobenius modules.

Apply this result to $U_\theta$ and to the closed Levi
gallery $Q_\theta$, over a field over which the contracted
product and both group actions are defined. Choose a nonzero
line of weight $s$ in the multiplicity of $\theta$ on
$Q_\theta$. Tensoring with this line embeds the relative
weight-$j$ space into the weight-$(j+s)$ space of $U_\theta$.
The scalar on the line is $q^{ns/2}$. Cancelling it gives
$q^{nj/2}$. Finally an invertible operator in characteristic
zero whose positive power is semisimple is itself semisimple.
\end{proof}

\begin{corollary}[Integral relative powers]\label{cor:relscalar}
For a periodic ribbon with integral $m'=2k/d$ and a
unipotent coefficient $\theta$, each occurring label $\rho$
has degree $m'(D_\rho-D_\theta)$. For all sufficiently
divisible $n$ the action of $(F^n)^*$ on the entire
multiplicity space is the scalar
\[
                    q^{nm'(k_\rho-k_\theta)/2}.
\]
\end{corollary}
\begin{proof}
The degree and weight are
\cite[Theorem~4.1]{ZThreeA}. Apply
Corollary~\ref{cor:scalar-arbitrary} to the single weight.
\end{proof}

\section{An exact correction on the completed monoid}\label{sec:correction}

Let $w_0$ be central and put $\lambda=E(\rho)$ for a unipotent
character $\rho$ of $\Gamma$. A word $b$ now has any finite
list of open positions $w$ and closed positions $\bar w$ with
$w\in W$. The latter require relative position at most $w$,
with the ordinary constant sheaf on the entire closure. Write
$L$ for the sum of the lengths, and put
\[
        P_0=P_\lambda(b),\qquad
        P_1=h^{-D_\rho}t^{-k_\rho/2}P_\rho(\Delta b).
\]
We initially allow Laurent powers in this normalization.
Let $m$ be the
least cohomological degree in which $\lambda$ or $\lambda^\vee$
occurs on a gallery of at most $N$ closed simple steps, including
the empty gallery. Such a gallery exists by unipotence and the
resolution of an open word by its closed subwords. This integer
is given by the matrices of Section~\ref{sec:direct-degrees}.

\begin{theorem}\label{thm:correction}
There is a unique pair of polynomials $J_0,J_1$ in $h,t^{1/2}$
with nonnegative integral coefficients and disjoint monomial
supports such that
\begin{equation}\label{eq:correction}
                 P_0+(1+h)J_0=P_1+(1+h)J_1 .
\end{equation}
Both corrections can be evaluated by finite intersection
matrices from the group, Frobenius, labels and word, including
when some closed orbit closures are singular. No multiplicity
of an open or singular gallery is needed as an input.
A monomial $h^{p+j}t^{j/2}$ of $P_0$ or $P_1$ satisfies
\begin{equation}\label{eq:correction-region}
     p\ge0,\qquad j\ge m,\qquad j\equiv m\pmod2,\qquad
                         2p+j\le 2L-m .
\end{equation}
For $J_0,J_1$ the last bound improves to $2p+j\le 2L-m-2$.
In particular the proposed translation holds at the upper
weight $2L-m$.
\end{theorem}

Once the support bounds are known, the formal correction
requires only the Euler identity
\cite[Proposition~3.3.27]{DMR}. Indeed
$A=(P_1-P_0)/(1+h)$ is then a polynomial, and
$J_0=A_+$, $J_1=(-A)_+$, where $A_+$ takes the positive
part coefficient by coefficient. The construction below
computes the actual row maps, proves the support bounds
and gives the two corrections from the ranks of maps on
a common list of smooth terms. The
calculation with simple steps in \cite[\S3]{ZGalleries} and
Section~\ref{sec:direct-degrees} provides part of the construction.
For singular steps we also need to construct the maps at the two
ends of a chain before imposing the Frobenius condition.

\subsection{Computing maps before identifying the ends}

Put $X=\mathcal B^2$ and $M=X^s$ for a list of $s\ge1$
positions. Here and until the end of this construction $M$ denotes the
ambient variety of pairs.
A chain with free ends is a list of flags in which each successive
pair lies over a common partial flag of some specified type $J$.
Thus a step can be simple, unrestricted ($J=S$), or an equality
($J=\varnothing$). The empty chain consists of one flag with
both ends equal. Take products $A$ of $s$ such chains and let
$p_A:A\to M$ remember the ordered pairs of ends.
These varieties are smooth projective by successive flag bundles.
Write $K_A$ for the constant sheaf on $A$ and put
$P_A=Rp_{A,*}K_A$, unshifted.
We work in the geometric constructible derived category, taking
equivariance for the finite group $\Gamma$ acting diagonally.
We use the Frobenius action on geometric maps. Choose a common
split power $\Phi$ over a field of size $Q$ defining all data.
We do not take derived invariants for Frobenius.

\begin{lemma}\label{lem:free-ends}
For any two products $A,B$ as above and any integer $j$ one has
\[
 \operatorname{Hom}^j_M(P_A,P_B)
    \simeq H^{\rm BM}_{2d_B-j}(A\times_M B,K)(-d_B),
                    \qquad d_B=\dim B .
\]
Here $\operatorname{Hom}^j$ means geometric maps into the
$j$th shift, with or without $\Gamma$-equivariance.
The spaces vanish in odd degrees and $\Phi$ acts by $Q^{j/2}$
in even degrees. In degree zero there is a computable basis
of cycles of dimension $d_B$, and ordinary global cohomology
is faithful on these maps.
\end{lemma}

\begin{proof}
Write $Z=A\times_M B$ and let $r:Z\to B$ be projection.
Proper base change and adjunction identify the left side with
maps $Rr_!K_Z\to K_B[j]$. The dualizing complex of $B$ is
$K_B(d_B)[2d_B]$, giving the stated Borel--Moore group.
The action of $\Gamma$ on this group is trivial since it
extends to the connected group $G^s$. Indeed the action on
ordinary cohomology of the proper variety $Z$ is constant on
the group by K\"unneth, and one can dualize. Taking invariants
for the finite group is exact.

We recall the paving argument in detail. For one pair of
chains read the first forwards and the second backwards, joining
them at their common last flag. This is a path with the final
flag equal to the initial one. First fix the initial flag at
$B_*$ and release the final flag, obtaining a smooth projective
based chain $Y$. Record the position of each successive flag
from $B_*$. At a step of type $J$ following position $x$,
the new position $y$ ranges over $xW_J$. Each choice gives a
Schubert cell in the fibre $P_J/B_*$, of dimension
$\ell(y)-\min_{v\in xW_J}\ell(v)$. Here we use $B_*$ as
the base Borel. The Schubert cell of the preceding flag
has a section of the orbit map from $B_*$, given by its root
subgroup coordinates. Transport by this section trivializes
the choices at the new step. Thus each nonempty list of
positions gives an affine space. A linear extension of the
coordinatewise Bruhat order gives a closed filtration. It
restricts to affine pavings of the based loop $Y_0$, with
last position one, and of its complement. Allowing the initial
flag to vary over the Bruhat cells and using the same sections
gives a paving for the unbased loops, and products give one
for $Z$. The Borel--Moore localization sequences now give
bases by closures of cells, all defined over a split field.
This proves the assertions on degrees and Frobenius, including
the twist in the displayed formula.

For faithfulness we need the surjection
\begin{equation}\label{eq:restriction-loop}
                         H^*(A\times B)\longrightarrow H^*(Z).
\end{equation}
Let $\widehat Y$ be the space of paths with variable first
flag, obtained by identifying just the last flags of the two
chains. It is a smooth projective tower of flag bundles over
$\mathcal B$. The paving above also gives a paving of the
complement of the loops in $\widehat Y$. Hence restriction
from $\widehat Y$ to the loops is onto by localization and
parity. For fixed first flag compare
\cite[Theorem~2.4.1 and Remark~2.4.2]{DCHL}.
All classes on $\widehat Y$ are generated by classes of the
individual flags. Indeed, restriction from $\mathcal B$ to
$P_J/B_*$ is onto by the Bruhat paving of the complement.
A fibre basis lifted from each successive flag restricts
to a basis over every point, since the connected group acts
trivially on the cohomology of the flag variety. Leray--Hirsch
at each step proves the assertion. These flag classes all
come from the two chains. Taking products proves
\eqref{eq:restriction-loop}.

For a cycle $Z'$ of dimension $d_B$ representing a map $u$,
the ordinary matrix is specified by
\[
   \int_B u(\alpha)\cup\beta
       =\deg\bigl([Z']\cdot(\alpha\boxtimes\beta)\bigr)
                    \quad(\deg\alpha+\deg\beta=2d_B),
\]
where $[Z']$ on the right is pushed to $A\times B$.
This follows from the adjunction just used, by the projection
formula and the trace on $B$. By \eqref{eq:restriction-loop}
and duality the matrix determines the map. A basis for each
smooth factor is obtained by the same flag bundle construction,
or by its cell closures. Thus ordinary matrix multiplication
and expansion in these independent matrices compute composition.
All the required intersections are on smooth projective
varieties and use the method of Section~\ref{sec:direct-degrees}.
\end{proof}

\subsection{Removing orbits, including singular boundary strata}

For the prescribed positions let $K_b$ denote on $M$ the
constant sheaf of their product, extended by zero. For a
locally closed set we use extension by zero inside its
closure followed by closed direct image. We use finite
decreasing towers $T_p$ of complexes, constant for small $p$
and zero for large $p$, with arrows $T_{p+1}\to T_p$.
Write $T$ for the initial object and $\operatorname{gr}^p T$
for the cone of this arrow. We explain the complexes used to
calculate maps so that the required Frobenius lifts can be
checked on the filtration.

\begin{lemma}\label{lem:deletion-tower}
There is a tower for $K_b$ with a filtered Frobenius structure
and $\operatorname{gr}^p T=P^p[-p]$, where each $P^p$ is
a finite sum of the $P_A$ with their standard structures.
The connecting arrows give a complex
$P^\bullet$ with degree-zero maps. Its terms and these maps
can be obtained by finite rational linear algebra on the
matrices of Lemma~\ref{lem:free-ends}.
\end{lemma}
\begin{proof}
Use the model by complexes of sheaves of $K$-modules on the
geometric pro-\'etale site with bounded constructible cohomology
\cite[Proposition~6.8.14 and Remark~6.8.15]{BSpro}.
Work with $\Gamma$-equivariant sheaves. There are enough
injectives by coinduction and the forgetful functor preserves
injectives by exact induction. Taking invariants of map spaces
is exact. Geometric Galois Frobenius pullback for the chosen
split power is an exact equivalence preserving injectives.

We represent the towers by finite decreasing filtrations of
bounded-below complexes of injectives. Their inclusions split
as graded objects, with associated graded complexes
$I_p[-p]$ where $I_p$ represents $P^p$. These models are
preserved by the cone construction below. For two such
towers $T,U$, with terms $P^p,Q^p$, let $D^r$ be the
subcomplex of the ordinary complex of maps consisting of
matrices carrying $T_p$ into $U_{p+r}$ for every $p$. In
graded splittings these are exactly the entries from column
$p$ to columns $q\ge p+r$. The finite filtration $(D^r)_r$
begins with a complex computing $R\operatorname{Hom}(T,U)$.
Its successive quotients are the direct sums of the complexes
of maps from column $p$ to column $p+r$, with the internal
differentials alone. A filtered map that is a quasi-isomorphism
on each graded piece is a filtered homotopy equivalence.
Indeed its levelwise cone has contractible graded pieces, since an
acyclic bounded-below complex of injectives is contractible.
Consequently the filtered endomorphism complex of the cone
is acyclic by the same matrix filtration, giving a filtered
contraction of its identity. Thus filtered Frobenius structures
up to homotopy act on this calculation by conjugation.

The spectral sequence of the matrix filtration is
\[
      E_1^{r,j}=\bigoplus_p
            \operatorname{Hom}^j(P^p,Q^{p+r})
          \quad\Longrightarrow\quad
            \operatorname{Hom}^{r+j}(T,U).
\]
On row zero the first differential is $d_Q f-(-1)^r f d_P$, with $d_P,d_Q$
the adjacent connecting arrows. We take the convention in
which these arrows are the entries increasing the column by
one in the cone differential. They square to zero on passing
to geometric morphisms by the tower triangles. The same
calculation with $r\ge0$ computes
the maps preserving the filtration, namely $D^0$.

Each row has scalar Frobenius $Q^{j/2}$ by
Lemma~\ref{lem:free-ends}. Higher differentials change the
row and vanish. In total degree zero only column zero can
have eigenvalue one. Thus $H^0(D^0)^\Phi$ is the space of
ordinary chain maps of internal degree zero, and the map to
$\operatorname{Hom}^0(T,U)^\Phi$ is the quotient by ordinary
chain homotopies. In fact the omitted incoming boundaries
are exactly those from column $-1$ on row zero. In either
calculation the sole quotient with eigenvalue one identifies
with the corresponding generalized eigenspace, on which
Frobenius is the identity.

For a chain map choose a filtered representative $f$ of its
unique $\Phi$-fixed class in $H^0(D^0)$. Form the tower
\[
       C_p=\operatorname{Cone}\bigl(
          T_{p+1}\xrightarrow{f}U_{p+1}\longrightarrow U_p\bigr).
\]
Its ordinary complex is the mapping cone of the chain map.
Indeed the graded pieces are $(Q^p\oplus P^{p+1})[-p]$ and
the adjacent arrows have diagonal entries $d_Q,-d_P$ and
upper right entry $f^{p+1}$. Since the filtered map is fixed
in $H^0(D^0)$, choose a filtered homotopy in its Frobenius
square. In a cone model the two diagonal Frobenius maps
and this homotopy in the upper right give the map on cones.
Both $f$ and the homotopy from the source at $p+1$ take values
in $U_{p+1}$, so the graded pieces have precisely the required
Frobenius structures. A shift of the result is accompanied
by reindexing its tower.

For a product of open orbits $O_x$, $x\in W^s$, let $J_x$ be
its unshifted extension by zero. Choose a reduced expression
for each entry. Take the proper direct image to the ends of
the alternating restriction complex on the corresponding
product of closed chains. Its terms are obtained by replacing
selected steps by equalities. This gives a tower for $J_x$,
since the intermediate flags of an open reduced expression
are unique. The adjacent maps are signed restrictions,
represented by transpose graphs of the inclusions. For a
filtered injective model, resolve this finite horizontal
complex vertically in the abelian category of complexes in
its given horizontal range. This category has enough
injectives and they are termwise injective. Indeed evaluation
has exact left and right adjoints given by two consecutive
copies joined by the identity, truncated to a single copy at
the appropriate endpoint. The right adjoints on injectives
supply embeddings, and exactness of the left adjoints gives
the assertion on terms. Apply direct image and take a
bounded-below injective resolution of the resulting vertical
complex in the same category of horizontal complexes on the
base. Evaluation is exact and preserves injectives, so this
procedure gives a resolution in each column. The finite horizontal
filtration of the total complex has the required graded pieces.
In column $p$ take the horizontal differential plus $(-1)^p$
times the vertical differential.
Comparison of resolutions gives the filtered Frobenius
structure.

For a closed lower set $D$ of orbits write $K_D$ for its
constant sheaf extended by zero. Start with $D=M$, given
by unrestricted steps. Remove a maximal orbit $O_x$ of the
current set using the triangle
\[
           J_x\longrightarrow K_D\longrightarrow
                  K_{D\setminus O_x}\longrightarrow .
\]
The first arrow spans a one-dimensional geometric Hom in
degree zero by open adjunction inside $D$ and connectedness
of $O_x$. It is Frobenius fixed. Solve the chain map equations
and choose a map nonzero modulo homotopies. The cone rule
gives the next tower. The map differs from the restriction
of the canonical extension map only by a nonzero scalar.
On the complement of $O_x$ in $D$ the map from $K_D$ to the
cone is a Frobenius-compatible isomorphism upon restriction.
This determines the desired structure by full faithfulness
of closed direct image. Removing orbits gives every lower set.

Finally the prescribed locus is $D\setminus D'$, where $D$
is the product of orbit closures and $D'$ is its closed subset
on which some open condition has dropped. If $D'$ is nonempty
it is connected, since all orbit closures in it contain
the product of the diagonals. Thus the restriction
$K_D\to K_{D'}$ again spans a one-dimensional Hom, by closed
adjunction. Use the cone rule with a shift of $[-1]$.
The arrow to $K_D$ restricts to an isomorphism off $D'$,
so the structure on the extension by zero is the required
one. If $D'$ is empty use $K_D$. At each stage only the
ordinary complex is needed for the next system of equations.
All coefficients of the systems are rational by the cycle
description, and taking kernels, images and quotients commutes
with scalar extension to $K$. This proves the construction.
\end{proof}

\subsection{Evaluating a cycle on the Frobenius gallery}

Write $Y=\mathcal B^s$ and let $\iota:Y\to M$ send
$(C_1,\ldots,C_s)$ to
\[
       ((C_1,C_2),\ldots,(C_{s-1},C_s),(C_s,F(C_1))).
\]
For $s=1$ this is the graph of $F$. Put
$A_F=A\times_M Y$. It is the smooth projective gallery
obtained by concatenating the chains and identifying the ends,
of dimension $\dim A-sN$. Repeated flags are retained at
equality steps. We have
$R\Gamma(Y,\iota^*P_A)=R\Gamma(A_F,K)$ by proper base change.

\begin{lemma}\label{lem:translated-graph}
For a basis cycle $Z'\subseteq A\times_M B$ of dimension
$d_B$, the action of its map after $R\Gamma(Y,\iota^*(-))$
is given by the following correspondence on $A_F\times B_F$.
Choose the open big cell $\mathcal O$ containing $1$ in
$G^s$, and write $g_0=\dim G^s$. Identify $\mathcal O$
with an open subset of $\mathbb P^{g_0}$ by the two opposite
unipotent groups and the split torus. Pull $Z'$ back by
\[
       a:\mathcal O\times Y\longrightarrow M,\qquad
                            (g,C)\longmapsto g\iota(C).
\]
In this pullback replace the two chains by their translates
by $g^{-1}$, acting in each of the $s$ factors. Take the
closure $Z''$ of the resulting cycle in
$\mathbb P^{g_0}\times A_F\times B_F$. With $\pi_{23}$ the
projection off the first factor use
\begin{equation}\label{eq:translated-cycle}
    \pi_{23,*}\bigl([Z'']\cdot
                [\{1\}\times A_F\times B_F]\bigr).
\end{equation}
Here $1$ is the point corresponding to the group identity.
\end{lemma}

\begin{proof}
Use the family after forgetting $\Gamma$-equivariance.
Only the map on the fibre at $1$ must be equivariant.
First, $a$ is smooth. At $g=1$ the normal coordinates to
$\iota$ are the differences at the $s-1$ common flags and
the difference at the Frobenius condition. Infinitesimal
translations on the $s$ factors give the images in the
respective tangent spaces of
\[
  (u_1-u_2,\ldots,u_{s-1}-u_s,u_s-dF(u_1))
             \qquad (u_i\in\operatorname{Lie}G).
\]
This operator on $(\operatorname{Lie}G)^s$ is invertible
since $1-dF$ is invertible. Each Lie algebra surjects onto
the corresponding flag tangent space. The other points
follow by translation. This proves smoothness and also the
dimension assertion for $A_F$, since
\[
       A\times_M(\mathcal O\times Y)
                   \simeq \mathcal O\times A_F
\]
by the prescribed translation of the chains.

In the description by $Rr_!K_Z\to K_B$ in
Lemma~\ref{lem:free-ends}, smooth base change pulls the
Borel--Moore class back to the ordinary smooth pullback
of the cycle. Indeed the map on the source of the trace
is proper base change and the identification of its
target with the shifted dualizing complex uses smooth
duality. Check equality first on the support of the pulled-back
cycle. On the smooth dense opens it is the smooth pullback
of the fundamental class. The complement on this support has
smaller dimension, so its Borel--Moore groups in the top
degree and the degree immediately below it vanish. Localization
gives equality on the support. We then push to the fibre
product, which can have larger components.
See also \cite{OlssonBM} for the cycle class formalism.
The relative dimension is $g_0-sN$, so the new cycle has
dimension $g_0+\dim B_F$. Push to
$\mathcal O\times A_F\times B_F$. This gives the map between
the two proper direct images to $\mathcal O$ by transitivity
of adjunction. In detail, the map is represented by the same
trace after precomposition with restriction from the product
over $\mathcal O$ to the product over $\mathcal O\times Y$.
On classes this is proper pushforward along the inclusion.
For these compatibilities see also
\cite[\S\S1.1.6--1.1.8]{Varshavsky}.

Both direct images are now constant complexes on
$\mathcal O$. The pushed class lies in ordinary cohomology
of their smooth product in degree $2\dim A_F$, with twist
$\dim A_F$. By K\"unneth and duality on $A_F$, its component
in degree zero on $\mathcal O$ gives the map on the fibres.
Equivalently, apply proper base change to $1\in\mathcal O$.
There translation is the identity and $a$ restricts to
$\iota$. The class of the closure restricts to the given
class on $\mathcal O$, so that its product with the point
class followed by integration gives exactly this component.
This proves \eqref{eq:translated-cycle}. In particular the
formula uses no assumption on the dimension or smoothness
of the intersection of $Z'$ with the single graph.
\end{proof}

The resulting map commutes with $\Gamma$. For use in the
invariant cycle lists of Section~\ref{sec:direct-degrees}
we can average its correspondence over the diagonal action
of $\Gamma$. All pairings with test cycles can be taken
directly on $\mathbb P^{g_0}\times A_F\times B_F$ by the
projection formula. The pair-stratum argument of that section
applies to any finite list of these galleries, allowing
several closed parabolic steps in each. At each step the
identical calculation in the relevant Schubert cell applies.
In particular the matrix algebra for the whole list recovers
all rectangular maps on each multiplicity block. We use one
copy in the list for each occurrence of a term. On left
multiplication, all ranks in a block must be divided by the
same column count $b_{\rho,j}$ computed for that entire list.

\subsection{The two rank calculations}

For the tower of Lemma~\ref{lem:deletion-tower}, first apply
$R\Gamma(Y,\iota^*(-))$ and take $\lambda$-multiplicities.
Let $W_0^{p,j}$ be the resulting space in degree $j$ on
$P^p$. Its weight is $j$. Compute its dimension and the
rank $r_0^{p,j}$ of the outgoing map to $W_0^{p+1,j}$ by
Lemma~\ref{lem:translated-graph} and the preceding matrix
rule. The rank of an absent arrow is zero.

For the other calculation prepend the open half twist to
the same list and take $\rho$-multiplicities in degree
$j+D_\rho$ on $P^p$. Denote the resulting space by $W_1^{p,j}$
and the outgoing rank by $r_1^{p,j}$. More explicitly, before
imposing the end conditions use the external product with
the unshifted extension by zero on the orbit of $w_0$,
and impose the conditions on $s+1$ pairs. On each free
chain term these two constructions are exactly evaluation
of the convolution of the closed kernels without and with
a preceding open half twist. Explicitly, write
$P_A=\boxtimes_i P_{A_i}$ and put
\[
          C_A=(P_{A_1}\odot\cdots\odot P_{A_s})[(s-1)N].
\]
It is pure of weight zero. Then $T(C_A)=R\Gamma(A_F,K)$ and
$T(D(\Delta)\odot C_A)=R\Gamma_c(X_{\Delta,A},K)[N]$,
where $X_{\Delta,A}$ is the gallery with the extra open step.
The degree shift is thus $N+r_\rho=D_\rho$.
By \cite[Theorem~3.3]{ZThreeA},
\begin{equation}\label{eq:equal-row-terms}
  \dim W_1^{p,j}=\dim W_0^{p,j}=:c^{p,j},\qquad
               W_1^{p,j}\ \text{has weight } j+k_\rho .
\end{equation}
Here all the closed parabolic steps have smooth closures.
Only the terms need be $G$-equivariant in this application
of purity. The maps preserve the finite group actions and
the split Frobenius, as required.

To evaluate $r_1^{p,j}$, choose a reduced expression of $w_0$
and use an additional alternating cube on its $N$ simple
letters. Its faces replace deleted letters by equalities.
In each column $a$ of this cube use ordinary cohomology of
the closed terms in degree $u=j+k_\rho$ on the $\rho$-block.
Denote the assembled space by $V_p^a$ and its cube
differential by $\delta_p^a$. The map $P^p\to P^{p+1}$
gives maps $f^a:V_p^a\to V_{p+1}^a$. They are computed by
\eqref{eq:translated-cycle} with $s+N$ pairs, using the
diagonal cycle of the prefix chains in the external product
with the given cycle. Deletions are transpose graphs.
The maps commute with deletions by functoriality of the
external product, pullback and direct image.

The weight spectral sequence of this additional cube
degenerates after its first differential. In weight $u$
the only possible nonzero cohomology of the row occurs at
\[
                  a=j+D_\rho-u=a_\rho
\]
by \eqref{eq:equal-row-terms}. This identifies $W_1^{p,j}$
and its map with the cohomology and induced map at that one
position. With $a=a_\rho$, the required rank is therefore
\begin{equation}\label{eq:corrected-rank}
 r_1^{p,j}=
 \nu\begin{pmatrix}\delta_p^a&0\\ f^a&\delta_{p+1}^{a-1}\end{pmatrix}
        -\nu(\delta_p^a)-\nu(\delta_{p+1}^{a-1}).
\end{equation}
As in \eqref{eq:det-degree}, projection to the first coordinate
proves this identity. If using left multiplication matrices,
divide the whole right side by the column count for $(\rho,u)$.
This computes the second rank using only smooth projective
intersection data.

\begin{proof}[Proof of Theorem~\ref{thm:correction}]
Take the two evaluations of the tower. In the first, the
groups $W_0^{p,j}$ are the first page with total degree
$p+j$ and weight $j$. In the second, the corresponding
total degree is $p+j+D_\rho$ and the weight is $j+k_\rho$.
Both first differentials act within rows, and every higher
differential vanishes by weights. Thus, initially allowing
Laurent polynomials, we have
\[
   C=\sum_{p,j} c^{p,j}h^{p+j}t^{j/2},\qquad
   R_\epsilon=\sum_{p,j} r_\epsilon^{p,j}h^{p+j}t^{j/2},\qquad
   P_\epsilon=C-(1+h)R_\epsilon \quad(\epsilon=0,1).
\]
Let $D$ be the coefficientwise minimum of $R_0$ and $R_1$.
Then $J_\epsilon=R_\epsilon-D$ gives \eqref{eq:correction}.
The difference $J_0-J_1=(P_1-P_0)/(1+h)$ determines its
positive and negative parts uniquely. In particular the pair
is independent of the tower, and is coefficientwise minimal
among all pairs of nonnegative corrections. The empty word
gives zero corrections by \cite[Theorem~3.3]{ZThreeA}.

It remains to prove the support bounds. This will also show
that no negative powers are needed. Work geometrically
in the ordinary complex $P^\bullet$. By the decomposition
theorem \cite[5.4.4--5.4.6]{BBDperverse}, each $P_A$ is a direct sum
of shifted simple perverse sheaves. These are the intersection
complexes $\operatorname{IC}_x$ of the product orbit closures,
in perverse normalization, because the endpoint maps are
$G^s$-equivariant and the orbit stabilizers are connected.
The splittings can be taken with finite $\Gamma$-equivariance.
In fact the multiplicity local systems on the open orbits
of the supports are constant with the canonical action, by
connectedness of the stabilizers. The isotypic decomposition
of each semisimple perverse cohomology sheaf is canonical,
and sections of the perverse truncations can be averaged
over the finite group.

Cancel an isomorphism component between any two simple
summands with the same shift in successive terms. This is
Gaussian elimination of a contractible pair in an additive
category, with the remaining differential given by the Schur
complement. It gives a chain homotopy equivalence after
either additive evaluation in each row. When no such pair
remains, the differentials induce zero on all perverse
cohomology. Indeed a nonzero component on a fixed perverse
cohomology is an isomorphism between equal simple factors.
Thus the remaining terms in column $p$ and perverse degree
$u$ are the homology in that column of the complex of $u$th
perverse cohomology sheaves.

Apply perverse cohomology to the original tower. Row $u$
on its first page is pure of weight $u$ by properness of
the endpoint maps and smoothness of the free chains. All
higher differentials vanish by weights. Each remaining
simple in column $p$ and row $u$ therefore occurs in a
weight-$u$ subquotient of \({}^{\rm p}H^{p+u}(K_b)\).
The sheaf $K_b$ has weights at most zero, since its stalks
are constant or zero. Its support has dimension $sN+L$.
The perverse weight and support bounds
\cite[\S2.2 and Theorem~5.4.1]{BBDperverse} give
\[
                  u\le p+u,\qquad p+u\le sN+L .
\]
Write $l_x=\sum_i\ell(x_i)$ for a product orbit. A summand
$\operatorname{IC}_x[-u]$ of a term has
$u=sN+l_x+2k$ for an integer $k\ge0$. Indeed its stalk on
$O_x$ contributes in degree $u-sN-l_x$ to the cohomology
of the fibre. The fibre is a product of paths with fixed
ends and has an affine paving. Fix the first flag and read
the path backwards from the prescribed last flag. At each
step the possible preceding flags at a given position from
the first are Schubert cells, trivialized over each successive
position as in Lemma~\ref{lem:free-ends}. It follows that
\[
                         p\ge0,\qquad l_x+2k+p\le L .
\]

The summand $\operatorname{IC}_x[-sN-l_x]$ occurs in the
product of closed chains for reduced expressions of the
entries of $x$, by the decomposition theorem and the
isomorphism over the open orbit. Hence on either evaluation
its contribution after the extra shift $[-2k]$ is a summand
of the table for a closed simple gallery of length $l_x$
with degrees raised by $2k$. We need only geometric degrees
for these summands, so no Weil splitting of a decomposition
is required.

For any closed simple gallery of length $l$, the degrees
of $\lambda$ belong to $[m,2l-m]$. For the lower bound,
apply the same decomposition to its single endpoint map
to $\mathcal B^2$. Each summand is a nonnegative degree
shift of an unshifted intersection complex, itself a
summand of a reduced closed gallery of length at most $N$.
The same holds for $\lambda^\vee$. Duality on the smooth
projective gallery gives the upper bound. All these degrees
have the parity of $m$, since the product of any two closed
galleries has no odd $\Gamma$-invariants by
Section~\ref{sec:direct-degrees}. Indeed one can use duality
on one factor so that the two representations paired in
the product are dual. The normalized second evaluation has
the same support on every such full term by
\eqref{eq:equal-row-terms}. We obtain
\[
       m+2k\le j\le 2l_x-m+2k,\qquad j\equiv m\pmod2,
\]
so that $2p+j\le 2(p+l_x+2k)-m-2k\le 2L-m-2k$.
This proves \eqref{eq:correction-region} on the remaining
row terms and hence on their homology.

At a fixed weight take the difference $P_1-P_0$. If it is
nonzero, division by $1+h$ preserves its smallest exponent
of $h$ and lowers its largest by one. Its quotient has
support equal to the union of the two correction supports
at this weight, by disjointness. This proves the stronger
bound, including polynomiality. If the difference is zero
both corrections vanish at that weight.
\end{proof}

\subsection{The two singular positions on four strands}\label{sec:four-letters}

\begin{example}[The full table for a singular closed position]\label{ex:singular-odd}
The first evaluation works without centrality of $w_0$.
Take split $\mathrm{GL}_4$ on a space $V$ and put
$X=X(\bar w)$ with $w=3412=s_2s_1s_3s_2$. The Schubert variety
is singular at the base flag. Indeed the root curves for
$s_1,s_2,s_3,s_2s_1s_2,s_2s_3s_2$ lie in it by the subword
criterion and give five independent tangent directions
in dimension four. Write $\chi_\nu$ for the unipotent label
of shape $\nu$ and put $u=h^2t$. We will obtain
\begin{align*}
 \sum_\nu P_{\chi_\nu}(\bar w)\chi_\nu
  ={}&(1+3u+5u^2+4u^3+u^4)\chi_{(4)}\\
     &+(u^2+u^3)(2\chi_{(3,1)}+\chi_{(2,2)})
       +h(u+u^2)\chi_{(2,1,1)}.
\end{align*}
We compute the restriction map directly in this small case.

For a flag $(L,P,H)$ of dimensions $1,2,3$ the two additional
rank conditions are $F(L)\subset H$ and $L\subset F(H)$.
Let $D$ be the variety of incident pairs $(L,H)$ satisfying
these conditions. Then $X$ is the projective line bundle of
planes between $L$ and $H$ over $D$. The four closed letters
of the reduced expression record one more plane $P'$ with
\[
              L+F(L)\subseteq P'\subseteq H\cap F(H).
\]
The triples $(L,P',H)$ form the smooth projective threefold
$S'=X(\bar s_1\bar s_3\bar s_2)$. Forgetting $P'$ gives a
proper map $f:S'\to D$, an isomorphism off the finite set
$\Omega$ of rational incident pairs. Indeed either the span
or the intersection determines $P'$ there. The exceptional
set $E'=f^{-1}(\Omega)$ has one projective line per pair.
Here and below one can take the reduced structures, which
do not change the cohomology. The cone of $K_D\to Rf_*K_{S'}$ is $K_\Omega[-2](-1)$ by
proper base change, with $K_\Omega$ extended by zero.
The map in degree two is restriction to the exceptional
lines followed by integration on each line.
The square in Figure~\ref{fig:exceptional} records the
exceptional fibres and the corresponding map in degree two.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\node (e) at (0,1.55) {$E'$};
\node (s) at (2.4,1.55) {$S'$};
\node (o) at (0,0) {$\Omega$};
\node (d) at (2.4,0) {$D$};
\draw[->] (e)--node[above] {$\iota$} (s);
\draw[->] (e)--node[left] {$p$} (o);
\draw[->] (s)--node[right] {$f$} (d);
\draw[->] (o)--(d);
\draw[black!30] (3.54,-.3)--(3.54,1.87);
\node (co) at (5.35,1.55) {$H^2(S')$};
\node (ce) at (8.85,1.55) {$H^2(E')$};
\node (cl) at (8.85,0) {$K[\Omega](-1)$};
\draw[->] (co)--node[above] {$\iota^*$} (ce);
\draw[->] (ce)--node[right] {$p_*$} node[left] {$\sim$} (cl);
\draw[->,ink] (co)--node[pos=.50,below left] {restriction and trace} (cl);
\end{tikzpicture}
\caption{The exceptional square for $3412$. The trace on each
projective line identifies the target with the permutation
module of rational incident pairs, with a Tate twist.}
\label{fig:exceptional}
\end{figure}

The threefold $S'$ is irreducible by density of its open
word and \cite[Proposition~8.4]{DM2006}. Its cohomology is
unipotent \cite[Proposition~3.3.10(i)]{DMR} and therefore
in the principal series in split type $A$ \cite{DMbook}.
It is even by the invariant product calculation with rational
complete flags. Its Euler multiplicities are the traces of
$(1+s_1)(1+s_3)(1+s_2)$ on Specht modules, by stratification
into open subwords. The eight terms have cycle types
$1^4,\,21^2,\,2^2,\,31,\,4$ with counts $1,3,1,2,1$.
The traces are $8,4,2,0,0$ in decreasing lexicographic order
of partitions. Duality and the two trivial extreme lines give,
up to twists,
\[
 H^2(S')\simeq H^4(S')\simeq
                3\chi_{(4)}+2\chi_{(3,1)}+\chi_{(2,2)}.
\]
Here we identify modules with their characters.
Young's rule gives
$K[\Omega]=\chi_{(4)}+2\chi_{(3,1)}+\chi_{(2,2)}
                   +\chi_{(2,1,1)}$.

To compute the image in $K[\Omega](-1)$, use the three
equality divisors of $S'$. They are reduced by transversality
of the graph, as in Section~\ref{sec:direct-degrees}, and
their components indexed by distinct values of the fixed
rational subspace are disjoint. Each piece is therefore
itself a Cartier divisor. The piece with $L$ fixed rational
restricts with degree $-1$ on each exceptional line with that
$L$ and zero on the others. Indeed the full first divisor is
cut out by $F(L)\to P'/L$, whose line bundle restricts to
$\mathcal O(-1)$ there. The divisor with $H$ fixed rational
gives the same degrees using $H/P'\to V/F(H)$. We obtain
all functions of $L$ and all functions of $H$. Their common
part consists of constants since any two lines lie in a
common rational hyperplane. Together they give
$\chi_{(4)}+2\chi_{(3,1)}$.

For a rational plane $W$, the piece with $P'=W$ has degree
one precisely on the lines over pairs $L\subset W\subset H$.
Indeed the rational points of the panel are simple fixed
points of Frobenius on the projective line, since the
derivative of the split Frobenius is zero. Let $A$ be this
incidence matrix, with
columns indexed by $W$, and let $B$ record just $L\subset W$.
Counting common incidents of two planes gives
\[
                     A^{\rm t}A=B^{\rm t}B+q(q+1)I .
\]
The right side is positive definite over the reals, so the
columns of $A$ are independent in characteristic zero.
Their span contains $\chi_{(2,2)}$ by Young's rule.
Thus restriction has kernel $2\chi_{(4)}$ and cokernel
$\chi_{(2,1,1)}$, both with twist $(-1)$. The latter gives
$H^3(D)$, of weight two. In higher degrees $D$ has the
cohomology of $S'$. The projective bundle factor $1+u$
now gives the displayed table. Replacing the singular step
by its four closed letters would give the projective line
bundle over $S'$ and lose both odd groups.
\end{example}

\begin{proposition}[Translation at the singular position $3412$]
\label{ex:singular-closed}
Suppose $G$ is split semisimple, $w_0=-1$, and $s_1,s_2,s_3$
form a standard chain of type $A_3$. Put $w=s_2s_1s_3s_2$.
For $\lambda=E(\rho)$ let $b_\nu$ be the multiplicity of
the Specht module $[\nu]$ on restricting the Weyl label of $\lambda$ to this
$\mathfrak S_4$, with all $b_\nu=0$ outside the principal series.
For the single closed position $\bar w$, with $u=h^2t$,
\begin{align*}
 P_0=P_1={}&b_{(4)}(1+3u+5u^2+4u^3+u^4)\\
 &+(2b_{(3,1)}+b_{(2,2)})(u^2+u^3)
                   +b_{(2,1,1)}h(u+u^2).
\end{align*}
In particular $J_0=J_1=0$. In split $\mathrm{Sp}_8$ take
the permutation subgroup and let the Weyl label of $\lambda$
be inflated from $(2,1,1)$ by forgetting signs. Both normalized
tables then consist entirely of the two odd terms.
\end{proposition}

\begin{proof}
Use Section~\ref{sec:small-trace} and set $B=B_2$ and
$C=B_1B_3=B_{\{1,3\}}$. Let $K_{\bar w}$ be the unshifted
constant kernel on the closure for $w$.
Before imposing any end condition there is a triangle
\[
 K_{\bar w}\longrightarrow BCB
 \xrightarrow{\,f\,}B[-2](-1)\longrightarrow K_{\bar w}[1],
 \qquad f=\pi(Bm_{\{1,3\}}B).
\]
Indeed in a common Levi flag variety the extra plane lies
between the span of the two lines and the intersection of the
two hyperplanes. It is unique unless both pairs agree, precisely
the support of $B$. There it ranges over a projective line.
Restriction to this locus gives $BB$, and $\pi$ integrates
the intermediate plane, with the sign of Section~\ref{sec:small-trace}.
The composite from $K_{\bar w}$ to $B[-2](-1)$ vanishes,
as its source is a sheaf in degree zero and its target is in
degree two. The induced map from the cone of the first arrow
to $B[-2](-1)$ is an isomorphism on stalks by proper base
change and integration on the exceptional fibres.

Evaluate on $\lambda$ and also on $\rho$ after prepending
$\Delta$, in the latter case subtracting $D_\rho=N+r_\rho$
from degree and $k_\rho$ from weight. In normalized degree $j$
the arrow is from the degree-$j$ space of $BCB$ to the
degree-$(j-2)$ space of $B$ with twist $(-1)$. Both terms
have normalized weight $j$ by \cite[Theorem~3.3]{ZThreeA}.
The first evaluation is ordinary parabolic induction of
Example~\ref{ex:singular-odd}, since the common parabolic
is rational. The Levi flag action factors through the split adjoint
group of type $A_3$. The central quotient comparison in
\cite[\S2.5]{ZThreeA} identifies the
unipotent labels with those for $\mathrm{GL}_4$. By split
Harish--Chandra branching the corresponding multiplicities
are $b_\nu$, with no contribution outside the principal
series. This gives $P_0$.
Already for the inflated label the resolution contributes zero
and the shifted target contributes $u+u^2$ on each side.
The connecting arrow raises degree by one, giving $h(u+u^2)$.

For the general rank calculation use either functor $U$
in Section~\ref{sec:small-trace}. In both cases $V=U(\mathbf1)$
is concentrated in degree zero, by rational complete flags
and the pure comparison. The map $m_I$ identifies $U^0(B_I)$
with $p_I V$ because $m_I[B_I,L_0]=[B_I,1]=p_I$ and
$[B_I,L_0]$ maps $p_I V$ isomorphically onto $U^0(B_I)$.
Moreover $\dim p_I V=\dim U(B_I)/|W_I|$. By purity and
rational partial flags these are exactly the dimensions of
the Young subgroup invariants in the restricted Weyl label.
Since $q^{-1}$ and $-q^{-1}$ have infinite multiplicative
order, deformation and Young's rule show that $V$ has shape
multiplicities $b_\nu$ for both functors.
For $B_i$ the two summands in degrees $0,2$ are identified
by left multiplication by $x_i$, since this replaces $L_0$
by $L_1$ inserting $x_i$ in the basis $1,x_i$.

Set $r=B m_{\{1,3\}}:BC\to B$. We show
\[
 \operatorname{rank} U^2(r)=d:=b_{(4)}+2b_{(3,1)}+b_{(2,2)}.
\]
Rotation to $CB$ and Example~\ref{ex:singular-odd} give
$\dim U^2(BC)=d+2b_{(4)}$. Right variables act by $\tau$
times the left variables on each product, so a linear form
equal at the two ends acts by zero since $\tau\ne1$. Hence $x_1,x_4$ kill
$U(B)$. Multiplying the image of $U^0(B_{\{1,2,3\}})$
in $U^0(BC)$ by $x_1,x_4$ on the left gives two independent
copies of dimension $b_{(4)}$ in the kernel. Indeed restriction
to $B_1$ kills the second and is injective on the first,
since before multiplication the further diagonal restriction is
$m_{\{1,2,3\}}$. For $B_3$ the roles reverse, with
$x_4=-x_3$ on $U(B_3)$. This gives the upper bound.

For the lower bound use the degree-two bimodule map
$\eta_i:\mathbf1\to B_i$, $1\mapsto x_i\otimes1-1\otimes x_{i+1}$.
The displayed tensor is central over $R$ by the quadratic
relation for $x_i$ over $R^{s_i}$. For $\{i,k\}=\{1,3\}$
insert $\eta_i$ immediately after $B$ in $BB_k$, commuting
the two end colours when needed. Following this by
$r$ gives $(x_i-x_{i+1})^{\rm R} Bm_k=-\tau x_2^{\rm L}Bm_k$
on evaluation, since $x_2+x_3$ also kills $U(B)$.
Restrict first from $B_{\{2,k\}}$ to $BB_k$. Under the
identification of $U^2(B)$ with $p_2V$ this gives the
subspaces $p_{\{2,k\}}V$. Their sum has dimension
$b_{(4)}+2b_{(3,1)}$, since their intersection is the common
trivial space. Inserting $\eta_2 C$ instead gives
$\eta_2m_{\{1,3\}}$. To read this map use $[B,\pi]$ with
$\pi=\pi_1$ for the basis $1,x_2$.
Then
\[
 [B,\pi]x_2^{\rm L}[B,L_0]=v p_2,\qquad
 [B,\pi]\eta_2=p_2 .
\]
The first identity is the dual basis calculation of
Section~\ref{sec:small-trace} and the second follows from
$\pi(\eta_2 B)=1_B$. Thus the identification
$m_2(x_2^{\rm L})^{-1}:U^2(B)\to p_2V$ is $v^{-1}[B,\pi]$.
The image also contains $v^{-1}p_2p_{\{1,3\}}V=p_2p_{\{1,3\}}V$.
On each $(2,2)$ copy this is a line, since
$p_1p_2p_1=p_{\{1,2\}}+v p_1$, $p_{\{1,2\}}$ acts by zero
and $p_{\{1,3\}}$ has rank one. This proves the lower bound.

Finally rotate the last $B$ to the front. Within each trace
the restriction $BCB\to BB$ becomes $Br:BBC\to BB$, two
copies of $r$ under the splitting $L_0,L_1$ of the first
two factors. In degree two the target summands are
$x_2^{\rm L}U^0(BB)$ and $x_2^{\rm mid}U^0(BB)$ respectively.
Undoing rotation interchanges these spaces, since rotation
takes the left variable to the middle one and the middle
variable to $\tau x_2^{\rm L}$. Integration kills the left
multiple and maps the middle multiple isomorphically onto
$U^0(B)$ by $\partial_2(x_2)=1$. Thus the degree-two rank
of $f$ is $d$. In degree four only the $L_1$ copy of
$U^2(r)$ contributes and $\pi:U^4(BB)\to U^2(B)$ is an
isomorphism, giving the same rank. There are no other target
degrees. Exactness of the triangle now gives $P_1=P_0$.
\end{proof}

\begin{example}[The trivial label in rank four]
For the same $w=3412$ in the permutation subgroup of split
$\mathrm{Sp}_8$ over $\mathbb F_5$ the trivial label gives
an independent check by open strata.

Take $\rho=\lambda=1$. Indeed $E(1)=1$, since the generic
degree is one and the group has no nontrivial linear character.
Each rational root group is generated by commutators with the
split torus, since its root takes a value different from one
over $\mathbb F_5$, and the root groups generate the split
simply connected group of rational points. Put $u=h^2t$.
For the single closed position $\bar w$ we obtain
\[
      P_0=P_1=1+3u+5u^2+4u^3+u^4,\qquad J_0=J_1=0.
\]
In fact the interval below $w$ has respectively $1,3,5,4,1$
elements by length, by the subword criterion. On each open
stratum the trivial character occurs only at the top with
multiplicity one \cite[Proposition~3.3.14]{DMR}. The same
holds with the half twist prepended, which adds $2N$ to
both degree and weight. The localization sequences on
invariants are short exact by parity. Replacing the singular
closed position by the four closed simple letters would give
$(1+u)^4$ and change two coefficients.
\end{example}

\begin{proposition}[Translation at the singular position $4231$]
\label{prop:4231}
Keep the hypotheses and notation of
Proposition~\ref{ex:singular-closed}. For $w=4231=s_1s_2s_3s_2s_1$
one has
\[
   P_0=P_1=(1+u)^2
    \bigl(b_{(4)}(1+u+2u^2+u^3)+b_{(3,1)}u^2+
                       b_{(2,2)}hu\bigr).
\]
\end{proposition}
\begin{proof}
First it suffices to take the principal series labels $\lambda$
of split $\mathrm{Sp}_8$ whose Weyl labels are inflated from
the Specht modules $[\nu]$ via $W(C_4)\to\mathfrak S_4$.
Indeed by \cite[Theorem~4.4]{ZThreeA},
for every closed position on this chain the two sides are
sums with the same coefficients $b_\nu$ of the split and
normalized unitary tables, respectively. For an inflated
label the only nonzero coefficient is $b_\nu=1$. The use of
this branching identity for a singular letter is legitimate
because it is obtained from a contracted product, with the
constant sheaf on the entire closed letter.

Write $B=B_1$, $A=B_{\{2,3\}}$, $C=B_{\{1,3\}}=BB_3$.
For two flags $(L,P,H)$ and $(L',P',H')$ the only
additional rank condition for $4231$ is $P\cap P'\ne0$.
This follows from the ranks of the northwest submatrices
of the permutation matrix. The local equation on the
Grassmannian chart of planes around $P=P'$ is the
determinant of a two-by-two matrix, singular at zero.
The product $BAB$ chooses a line in $P\cap P'$. Indeed the inner
two flags have that line in common and otherwise keep the
respective planes and hyperplanes of the endpoints.
It is unique for distinct planes. Over $P=P'$ the choices
form a projective line. Thus we have a triangle
\[
 K_{\bar w}\longrightarrow BAB
     \xrightarrow{\ f\ } C[-2](-1)\longrightarrow K_{\bar w}[1].
\]
To form $f$, restrict $A$ to $B_3$ and integrate the
intermediate line in $BB_3B$ after commuting $B_3$ past
the last $B$. The cone identification follows by proper
base change and integration on the exceptional lines, as
in the preceding proposition.

We determine the pure terms for the first evaluation in
$\mathrm{GL}_4$. The common plane for $C$ is rational, so its
table, written as a character-valued polynomial, is
\[
 (1+u)^2(\chi_{(4)}+\chi_{(3,1)}+\chi_{(2,2)})
\]
by Young's rule. The gallery for $BA$ consists of flags with
$F(L)\subset P$. Forgetting $H$ gives a projective line
bundle over
\[
       Z=\{(L,P):L+F(L)\subseteq P\}.
\]
This is the blowup of projective three-space at its rational
points. Indeed the rational map $L\mapsto L+F(L)$ is the
projectivization of the image of $F(L)$ modulo $L$. In a
coordinate chart with $L$ spanned by $(1,a_1,a_2,a_3)$
its three entries are $a_i^q-a_i$. They generate the ideal
of the reduced rational points, and near each such point
they are regular parameters, since the Jacobian is $-1$
times the identity. The incidence condition states
that this triple is proportional to the chosen line $P/L$.
In these parameters the usual three affine charts are
exactly the charts of the blowup.

A rational point is replaced by a projective plane.
The pullback of the cohomology of projective three-space
is split injective by pushforward, since the map has degree
one. The cone of the map of constant sheaves to the direct
image has one copy in degrees two and four per rational
point, by proper base change. Hence the extra cohomology
in each of these degrees is the permutation module of the
rational points, with its Tate twist. This module has
character $\chi_{(4)}+\chi_{(3,1)}$. Rotating the last $B$
of $BAB$ to the front splits off one more projective line
by the splitting of $BB$. Thus the table of $BAB$ is
\[
 (1+u)^2\bigl(
    (1+2u+2u^2+u^3)\chi_{(4)}
                      +(u+u^2)\chi_{(3,1)}\bigr).
\]
The pure comparison gives the same normalized terms in
the second evaluation.

It remains to show surjectivity of $f$ on the shapes
$(4)$ and $(3,1)$ for both evaluations. In each case
$U^0(C)=p_{\{1,3\}}V$ is one-dimensional. It generates
$U(C)$ under the left polynomial action. Indeed
$1,x_1,x_3,x_1x_3$ are a basis of $R$ over
$R^{W_{\{1,3\}}}$. For insertion $L_a$ of a basis element
$a$, one has $a^{\rm L}[C,L_0]=[C,L_a]$ in the notation
of Section~\ref{sec:small-trace}, with $L_0$ denoting
insertion of the unit.
As $f$ respects the endpoint action, it suffices to have
a nonzero map in degree two. Compose with restriction
$C\to B$ at the third colour. The resulting map is
\[
                    BAB\xrightarrow{B m_{\{2,3\}} B}BB
                            \xrightarrow{\pi}B[-2](-1)
\]
by base change, where $\pi$ uses $\partial_1$ on the
intermediate line.

For the lower bound write $m_C=m_{\{1,3\}}$,
$m_A=m_{\{2,3\}}$. Work with the underlying graded spaces,
so $f$ lowers degree by two before shifting the target.
Use the degree-two horizontal operator
\[
       g=[B,(L_0\eta_1) A B]:U(A)\longrightarrow U(BAB).
\]
Here the representative $AB\to BBAB$ inserts
$L_0\eta_1(1)=x_1\otimes1\otimes1-1\otimes1\otimes x_2$.
By the preceding base change one has
\[
       m_C f=m_1\pi(Bm_A B),\qquad
       m_C f g=[B,m_A B]=p_1m_A .
\]
Indeed the second identity follows from
$(B m_1)(B\pi)((L_0\eta_1)B)=1_B$. Both sides are
bimodule maps, so evaluate at $1\otimes1$. The first
term vanishes by $\partial_1(1)=0$ and the second gives
$1\otimes1$ by $\partial_1(-x_2)=1$.

On $U^0(A)$ the image is $p_1p_{\{2,3\}}V$. In either of
the two shapes under consideration $p_{\{2,3\}}V$ is a line
by Young's rule. The operator $p_1$ is injective on it.
Indeed a vector $z$ in its kernel on that line would have
$T_1 z=-z$ and $T_2 z=vz$. The braid relation then gives
$vz=-v^2z$, forcing $z=0$ since $v=\pm q^{-1}$.
This proves the required surjectivity. For shape $(2,2)$
the source is zero, so the shifted target contributes through
the connecting arrow, giving $hu(1+u)^2$. For the two
remaining shapes both terms vanish. Subtracting $u$ times
the target table on the surjective shapes gives the formula.
\end{proof}

\begin{theorem}[Closed positions on short chains]\label{thm:small-chains}
Let $G$ be split semisimple with $w_0=-1$ and let $W_I$ be a
product of standard chain groups of types $A_1,A_2,A_3$.
For any $w\in W_I$ the two tables of the single closed
position $\bar w$ coincide for every unipotent label.

Write $D_L(w)=\{s:\ell(sw)<\ell(w)\}$ and
$D_R(w)=\{s:\ell(ws)<\ell(w)\}$. Before $\bar w$ insert
any list of simple letters from $D_L(w)$ and after it any
list from $D_R(w)$, each open or closed. If $a$ of the
inserted letters are open and $c$ are closed, both tables
are multiplied by $u^a(1+u)^c$.
\end{theorem}
\begin{proof}
First consider one chain. Apart from $3412$ and $4231$,
all the indicated closures are smooth. Up to length three a
reduced expression either has distinct indices or represents
a parabolic longest element. The four elements of length four
other than $3412$ are the products of $w_{\{1,2\}}$ with
$s_3$ or of $w_{\{2,3\}}$ with $s_1$, in either order.
In these cases take the gallery of closed parabolic longest
positions on the disjoint sets of indices. Its image is
the closure by length additivity and properness. Each
intermediate subspace is given by one of the endpoints,
since its dimension index occurs in at most one block.
This gives a regular inverse and the gallery is a smooth
bundle in stages. The two length-five cases $3421,4312$
require a single line--hyperplane incidence $L'\subset H$
or $L\subset H'$, again smooth bundles. The longest position in
$\mathfrak S_4$ allows every pair. This list also covers the
shorter chains. Apply \cite[Theorem~3.3]{ZThreeA}
in the smooth cases and Propositions~\ref{ex:singular-closed}
and~\ref{prop:4231} in the other two.

For each $n=2,3,4$, use split $\mathrm{Sp}_{2n}$ with its
permutation parabolic. As in the proof for $4231$, take the
Weyl label inflated from $[\nu]$ for each $\nu\vdash n$.
The two branching identities
\cite[(4.5)--(4.6)]{ZThreeA}
give for the single-chain split and unitary polynomials
$P_\nu^+$ and $P_\nu^-$
\[
 P^+_\nu(\bar w)
   =h^{-D_\nu}t^{-k_\nu/2}P^-_\nu(\bar w\Delta_I),
       \qquad \Delta_I=\underline{w_I}.
\]
For a product, the closed condition factors in the Levi.
Multiply the individual identities by K\"unneth and sum
over partition tuples with their branching multiplicities.
The same two branching identities give the first assertion.

Finally if $s\in D_L(w)$ the interval below $w$ is stable
under left multiplication by $s$. Indeed use a reduced
expression beginning with $s$ in the subword criterion.
A reduced subword using the initial letter shortens upon
left multiplication, and otherwise one can include it when
the length increases. Moving the first flag in its $s$-panel
therefore preserves the closed condition, by the panel
Bruhat decomposition. The same holds at the other end for
a right descent. Forget the flag between $\bar w$ and an
adjacent inserted letter. The fibre is the panel for a closed
letter and the panel minus its distinguished section for an
open one. The subset in the second case is an affine-line
bundle. A line bundle of nonzero degree on the panel gives
the projective bundle basis over $K$. Thus the closed case
contributes $1+u$ and compactly supported integration in the
open case contributes $u$. Both descriptions commute with
the group action and split Frobenius, including after
prepending $\Delta$. Repeat for the remaining letters.
\end{proof}

\begin{example}[Mixed words of unbounded length]
In split $\mathrm{Sp}_8$ let $\lambda$ have Weyl label
inflated from $(2,2)$. Both descent sets of $4231$ are
$\{s_1,s_3\}$. For $r\ge0$ the word
\[
             s_1\,\bar s_3\,\overline{4231}\,(s_1s_3)^r
\]
therefore has $P_0=P_1=h u^{2r+2}(1+u)^3$. All four
nonzero coefficients occur in odd degrees and
$J_0=J_1=0$.
\end{example}

\begin{example}[Which side receives the correction]\label{ex:direction}
Take the eight-strand word and the two-column restriction
of \cite[Theorem~9.6]{ZThreeA}.
Let $c$ denote the multiplicity of $[2^4]$ on restriction to
the permutation subgroup on those strands. The complete
difference is
\[
         P_0-P_1=c\,\mathbf1_{\{q=3\}}
                        (h^{27}+h^{28})t^{11}.
\]
Consequently
\[
       J_0=0,\qquad J_1=c\,\mathbf1_{\{q=3\}}h^{27}t^{11}.
\]
Thus the normalized half-twist side receives the additional
pair. In general the losses $L_{q^{-1}},L_{-q^{-1}}$ relative
to a generic parameter in
\cite[Corollary~4.6]{ZThreeA} satisfy
\[
              J_0-J_1=L_{-q^{-1}}-L_{q^{-1}}
\]
where both constructions apply. Common losses do not enter
the minimal corrections.
\end{example}

\section{Open letters and the lowest weight}\label{sec:bottom}

Continue to assume $w_0$ central.
We give lower bounds involving the positions required to
be open. For a word $b$ write $b^\circ$ for the word obtained
by dropping its closed positions, and $a$ for the length of
$b^\circ$. Use $\beta$ for the projection of open braid words
to $W$. A shortest word for $\lambda$ means an open word of
least length on which $\lambda$ occurs. Its length is $m$.
Indeed \cite[Proposition~3.3.21 and Corollary~3.3.22]{DMR}
give the following facts. Such words are reduced, they are
also shortest for the dual, and their multiplicities occur only
in degree and weight equal to their length. On any open word
the cohomology vanishes below the length. Stratifying closed
simple galleries by open subwords therefore identifies the
least length with the integer $m$ used in
Theorem~\ref{thm:correction}. The Weyl images of shortest words
belong to a single $\phi$-twisted conjugacy class $\mathcal C$.

Let $\ell_R$ count the smallest number of reflections needed
for a product, allowing all reflections in $W$. For an open
word $v$ set
\[
             d(v)=\min_{y\in\mathcal C}
                             \ell_R(\beta(v)y^{-1}).
\]
For comparison, \cite[Theorem~6.3]{ZConcentration} gives the
open-word bound on the side without the half twist.

\begin{proposition}\label{prop:open-bound}
Every monomial $h^it^{j/2}$ of either $P_\epsilon$ or
$J_\epsilon$ satisfies
\begin{equation}\label{eq:open-bound}
                i\ge a,\qquad 2i-j\ge a+d(b^\circ).
\end{equation}
Consequently the two normalized tables agree in all degrees
for open words with $d(b)\ge L-m$. For every open word they
agree at weight $m$.
\end{proposition}

\begin{proof}
First suppose that all positions are open, so $a=L$.
Use the convolution and the symbols $\Delta_w,\nabla_w,\mathcal T$
of Section~\ref{sec:coeff-small}, now retaining Tate twists.
Choose a common split power fixing the finite group, the Weyl
representatives and base points in the stabilizer torsors.
In this notation $\Delta_b$ is the product of the standards
and $H=\Delta_{w_0}$ has shift $[N]$. Fix a shortest word $v$
for $\lambda$. Put $\eta_0=\lambda$, $\eta_1=\rho$.
The $\eta_\epsilon$-part of
$\mathcal T(\nabla_v H^\epsilon)$ is nonzero and concentrated
in degree $\epsilon r_\rho$ and weight $m+\epsilon k_\rho$.
Indeed the assertion holds with the closed simple letters
of $v$ shifted by $[1]$, by minimality and
\cite[Theorem~3.3]{ZThreeA}. All proper closed subwords
give zero on this part with the corresponding suffix.
Replacing the shifted closed letters by costandards changes
the product by terms on these proper subwords, since the
cone of the map from the shifted constant kernel of a
closed panel to $\nabla_s$ is $\mathbf1(-1)$ by purity for
the diagonal divisor.
Here a final half twist can be moved to the front by cyclic
transport, since $\phi(w_0)=w_0$.

For a monomial of $P_\epsilon$, semisimplicity now gives a
nonzero contribution in degree $p=i-L$ and weight $w=j-m$ to
\[
 R\operatorname{Hom}_\Gamma\bigl(
       \mathcal T(\nabla_v H^\epsilon),
       \mathcal T(\Delta_b H^\epsilon)\bigr).
\]
Use \cite[Lemma~7.2]{ZThreeB} with its left adjoint
$f_!p^*[2D](D)$, where here $p$ in the functor denotes the
projection and $D=\dim G-N$. For $x\in W$ of length $e$, the
stabilizer in that argument has dimension $D-e$. Its compact
cohomology in degree $2(D-e)-u$ consists of copies of
$K(-(D-e)+u)$ for $u\ge0$, by the torus and affine factors.
Thus the source terms after adjunction are
\[
       \Delta_x\nabla_v H^\epsilon
       \Delta_{\phi(x)^{-1}}[u](e+u).
\]
Move the final standard to the target using its inverse
$\nabla_{\phi(x)}(e)$. The common $H^\epsilon$ cancels
because it commutes with every costandard by centrality.
Moving $\nabla_v$ across gives the terms
\begin{equation}\label{eq:open-flag}
 R\operatorname{Hom}_G
       (\Delta_x,\Delta_b\nabla_{\phi(x)}\Delta_{v^{-1}})
                       [-u](m-u).
\end{equation}
We have used $\nabla_s\Delta_s=\mathbf1(-1)$ at each letter,
where $\mathbf1$ is the unshifted diagonal kernel.
The twist on the source contributes $-e-u$ to the Hom,
the final standard contributes $e$, and moving $\nabla_v$
contributes $m$. Their sum is $m-u$.

Starting at $\nabla_{\phi(x)}$, append the letters of
$v^{-1}$ and then prepend the letters of $b$ from right to
left. In multiplying $\nabla_z$ on the right by $\Delta_s$,
a descent gives $\nabla_{zs}(-1)$. An ascent gives the pieces
\[
                   \nabla_{zs},\qquad \nabla_z,\qquad
                                \nabla_z[-1](-1).
\]
For the latter rule use the triangle of
$\Delta_s\to\nabla_s$ and the two diagonal pieces
$\mathbf1[1],\mathbf1(-1)$ of its cone, as in
\cite[Lemma~7.1]{ZThreeB}. Transposition gives the left rule.
By adjunction $j_y^*\dashv Rj_{y*}$ and
$j_y^*\Delta_x=0$ for $x\ne y$, Hom from $\Delta_x$ to a
costandard is zero unless its index is $x$. At $x$ it is
the cohomology of the classifying space of the stabilizer.
A term of degree $c$ there has $c\ge0$ and weight $w'\le 2c$.
Indeed the simplicial presentation in degree $n$ uses the
$n$th power of the stabilizer. Its cohomology in degree $v'$
has weight $2v'$ and contributes to degree $n+v'$.

The indices start and end at the same length, so there are
equally many descents and moving ascents, say $h_0$ each.
Let $f_0$ and $l_0$ count stationary steps with and without
the shift $[-1]$, respectively. Formula~\eqref{eq:open-flag}
gives
\[
 \begin{aligned}
 L+m&=2h_0+f_0+l_0,\qquad p=f_0+u+c,\\
 w&=2h_0+2f_0-2m+2u+w',\\
 2i-j-L&=2p+L-w-m=f_0+l_0+2c-w'\ge f_0+l_0 .
 \end{aligned}
\]
Reinserting the omitted reflections changes the final
index from $x$ to $\beta(b)\phi(x)v^{-1}$, at cost at most
$f_0+l_0$ reflections. Here we identify the reduced $v$
with its Weyl image. Since $xv\phi(x)^{-1}\in\mathcal C$,
this proves both inequalities.

In the general case stratify each closed position by its
open orbits. A stratum of length $a+b_1$ inserts $b_1$
simple letters into $b^\circ$. This reduces the reflection
distance by at most $b_1$, by conjugation invariance of
reflection length. The bounds on the strata therefore imply
\eqref{eq:open-bound} by localization. Both bounds pass to the
corrections by the smallest-exponent argument in the proof of
Theorem~\ref{thm:correction}. For an open word with
$d(b)\ge L-m$, these inequalities force $2i-j\ge2L-m$,
excluding any correction. At $j=m$ the bound $i\ge L$
alone does the same for open words.
\end{proof}

\begin{example}
In split type $B_n$ take $\lambda$ in the ordinary principal
series, meaning that it occurs on rational complete flags.
Then $m=0$, $\mathcal C=\{1\}$. For the open Coxeter word
$s_1\cdots s_n$ in the usual signed permutation model the
product is a negative $n$-cycle. It has no fixed vector.
A product of $r$ reflections fixes the intersection of their
hyperplanes, of codimension at most $r$. Hence $d(b)=n$,
and the half-twist formula holds at every weight of this word.
\end{example}

For a word with arbitrary closed positions, choose reduced
expressions for every position and retain the distinction
between open and closed slots. Take all subsequences of
$m$ slots which, when read as open, are shortest words for
$\lambda$. For each such subsequence count its closed slots.
Write $d_-$ and $d_+$ for the least and greatest of these
counts when the list is nonempty.

\begin{theorem}\label{thm:lowest-mixed}
If the list is empty, the weight-$m$ row is zero on both
sides. Otherwise the degrees in that row belong to
\[
                 [a+d_-,a+d_+]
\]
for the two tables and to $[a+d_-,a+d_+-1]$ for their
corrections. In particular, the translation at weight $m$
holds whenever $d_-=d_+$. This includes all words when
$\lambda$ belongs to the ordinary principal series.
\end{theorem}
\begin{proof}
First we justify replacing each closed position by the
closed simple steps of its reduced expression at this one
weight. Consider the map from the chain to the orbit closure
forgetting the intervening flags. Every geometric fibre
is connected. In fact, for fixed endpoints, the penultimate
flag runs over the intersection of the last panel with the
Schubert variety prescribed by the prefix. The panel has a
point and an affine line as its two strata relative to the
first flag, the point having smaller position. By the lower
ideal property the intersection is a point or the full
panel. The fibres over the penultimate flag are connected by
induction, and the projection is proper. This proves the
claim, starting with a single step. The same fibres have
affine pavings as in the proof of
Theorem~\ref{thm:correction}.

The cone of the unit map from the constant sheaf of the
closure to the proper direct image thus has stalk cohomology
only in even degrees $2k\ge2$. On each orbit its cohomology
sheaves are sums of $K(-k)$ by the paving and connected
stabilizers. After imposing the gallery conditions, stratify
this position by orbits and apply proper base change and
truncation. Each piece has normalized weights at least $m+2$
by Theorem~\ref{thm:correction} for the word with that open
position. This works also with a preceding half twist and
the corresponding normalization. The unit therefore gives
an isomorphism at weight $m$ on both sides. Open positions
can always be expanded along reduced expressions.

For closed simple steps a nonzero normalized degree-$m$
space requires a shortest subword. Indeed both dimensions
are equal by \cite[Theorem~3.3]{ZThreeA}, and on the first
side stratification by open subwords gives the assertion
by minimality and the lower degree bound for open words.
An open word contributing at weight $m$ on either side must
likewise contain a shortest subword. Resolve it by closed
subwords. In the weight-$m$ row some closed term must have
nonzero normalized degree-$m$ space.

Now stratify the closed slots alone by open steps and
equalities. A contributing stratum retains all $a$ open
slots and at least $d_-$ of the closed slots. Its normalized
degree is at least $a+d_-$ by
Proposition~\ref{prop:open-bound}. Conversely, resolve the
open slots alone by the alternating cube. Each contributing
closed term must retain at least $m-d_+$ of the open slots,
so its column is at most $a-m+d_+$. Adding $m$ gives the
upper bound. Either argument gives vanishing for an empty
list. Division by $1+h$ gives the bound for the corrections.
Finally, for a principal series label the unique subsequence
of length zero has count zero, also when the entire list
is empty. Identity positions may be removed throughout,
since the corresponding pair of flags is equal.
\end{proof}

\begin{corollary}[The principal series at weight zero]\label{cor:principal-zero}
Suppose $m=0$. Let $\mathcal C_0$ and $\mathcal O_0$ be the
sets of $\phi$-orbits of simple reflections met by the closed
and open slots, respectively, after expansion. For a set $D$
of such orbits put $d(D)=\dim V_\lambda^{P_{\bigcup D}^F}$.
Then
\[
 [t^0]P_0=[t^0]P_1
   =h^a\sum_{D\subseteq\mathcal O_0}
                   (-1)^{|D|}d(\mathcal C_0\cup D).
\]
In particular an orbit meeting both kinds of slots forces
vanishing in weight zero.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:lowest-mixed} it suffices to compute the
first table, and the only possible degree is $a$. For a
closed simple list whose support meets precisely the orbits
in $D$, put $I=\bigcup D$. Projection to the common rational
partial flag of type $I$ has fibres the corresponding closed
galleries in $L_I$. Indeed $I$ is $\phi$-stable, so Lang's
theorem for the connected group $P_I$ gives a representative
in $\Gamma$ for each rational partial flag. The end condition
in the fibre is therefore given by $F|_{L_I}$.
Each fibre is irreducible. Its open
gallery is dense by the boundary dimension computation and
irreducible by \cite[Proposition~8.4]{DM2006}, since the
support meets every diagram orbit in $I$. The empty list
has point fibres. Thus degree zero is the permutation
module $K[\Gamma/P_I^F]$, and Frobenius reciprocity gives
the multiplicity $d(D)$.

In the cube resolving the $a$ open slots, retaining a set $T$
gives column $a-|T|$. Taking the Euler characteristic in
weight zero and accounting for the final degree $a$ gives
the sign $(-1)^{|T|}$. Within any orbit meeting the open
slots the sum of signs over nonempty choices is $-1$.
Grouping by the orbits retained proves the formula.
\end{proof}

\begin{example}
Let $s,r$ be the simple reflections in split type $B_2$.
Consider $s\,r\,\bar s\,\bar r$ with $\lambda$ the
cuspidal unipotent character.
By \cite[Lemma~4.3.2(iv)]{DMR}, with $u=h^2t$, the
$\lambda$-polynomials on the closed words for $sr,rs$
are $u$, and the empty word and either single letter give
zero. Thus $m=2$. Here $d_-=0$ and $d_+=2$.
In the weight-two row the cube resolving the first two
letters is
\[
                 0\longrightarrow K^2\longrightarrow K
                     \qquad (p=0,1,2)
\]
on both sides. In fact the full closed $srsr$ maps to
the unrestricted position and hence has zero bottom row,
by the resolution argument above and cuspidality. For the
one-deletions $rsr,ssr$ the closed polynomials are
$(1+u)u$. This follows by cyclicity and the projective
bundle formula at a repeated letter. Restriction from the
closed $ssr$ to the closed $sr$ is an isomorphism on this
row. It is pullback by a section of the projective line bundle forgetting
the intermediate flag, and the second bundle summand
contributes only at higher weights, also after a half twist.
Thus both sides have a single copy in degree three, strictly
inside the allowed interval.

For the mixed word of \cite[Theorem~7.1]{ZThreeA}, the principal
series assumption gives $m=0$ and the word has $a=14$.
The tables agree at weights zero and $50$, whereas their
weight-$22$ rows differ over $\mathbb F_3$.
\end{example}

\begin{theorem}[The lowest weight in rank two]\label{thm:rank-two-lowest}
Suppose $W$ is of type $B_2$ or $G_2$, including the forms
with interchanged simple reflections. For every completed word
and every unipotent label, the two tables agree at weight $m$.
\end{theorem}
\begin{proof}
For type $B_2$ see also the formulas of \cite[\S4.3]{DMR}.
Assume $m>0$ by Theorem~\ref{thm:lowest-mixed}. By its proof
we can use simple letters throughout. Call a nonempty list
cyclically alternating if successive letters differ and the
last differs from the $\phi$-image of the first. An empty expansion contributes
nothing for $m>0$, so we may assume the list is nonempty.
A shortest word is cyclically alternating. For $m\ge2$, failure of
this condition would expose a square after a twisted cyclic
shift, contrary to reducedness. In the single-letter case with $\phi=1$ the
closed gallery is a union of projective lines over rational
panels. Both its cohomology groups are permutation modules
on those panels, hence have only principal series constituents
by pullback to rational complete flags. This rules out that
case. All cyclically alternating lists of length $m$ give the
same positive multiplicity $h_*$ by cyclic transport.

An open cyclically alternating list of length $l$ is periodic.
Indeed its $2N$ successive diagram translates spell an
alternating word of length $2Nl$, the $l$th power of the full
twist. Here $N$ is the order of the product of the two
different simple reflections and is even. The ribbon at the
empty parabolic is non-extendable. By
\cite[Corollary~10.5]{ZThreeB} its only possible
$\lambda$-weight is $lk_\lambda/N$. Taking $l=m$ gives
$k_\lambda=N$. For $l=m+2$ the open weight-$m$ row therefore
vanishes.

For a list $U$ write $V_\epsilon(U)$ for the normalized
degree-$m$ space obtained using all letters of $U$ as closed
steps on side $\epsilon$. We need two facts about restrictions.
First, restriction to all detecting $m$-subsets jointly is
injective. Indeed, for $|U|>m$ the common kernel of all
one-deletion maps would contribute in normalized degree and
weight $m$ for the open list by the cube. This is impossible
by Proposition~\ref{prop:open-bound}. Now iterate. Second, at
two equal successive letters, either deletion is an isomorphism
and the two maps agree under the identification of the shorter
lists. The intermediate flag is a projective line bundle over
the compressed gallery. Its second summand has normalized
weights at least $m+2$, so either section is inverse to
pullback at the required weight.

Deletion of one of two equal letters at the cyclic junction
is also an isomorphism, with the comparison there made after
applying $\phi$ to the first letter. To check this on the
second side, use the unshifted convolution of
Section~\ref{sec:coeff-small}. Write $C_s$ for the constant
kernel on the simple closure, extended by zero, and
$\mathbf1$ for the diagonal kernel. The triangle
\[
                  \Delta_s[-1]\longrightarrow C_s
                        \longrightarrow\mathbf1
                        \longrightarrow\Delta_s
\]
has nonzero last map spanning
$\operatorname{Hom}^0_G(\mathbf1,\Delta_s)$.
Indeed $\operatorname{Hom}_G^i(\mathbf1,C_s)=0$ for $i=0,1$
by purity for the smooth divisor of equal flags in the
closure. Conjugation by the invertible kernel $\Delta_{w_0}$
preserves $\Delta_s$ by the braid relations and preserves
$\mathbf1$. Rescaling the isomorphism on $\Delta_s$ thus
identifies the triangles compatibly with restriction to
$\mathbf1$. For a list beginning with $s$ and ending with
$\phi(s)$, write $A$ for the intervening product of closed
kernels and $H=\Delta_{w_0}[-N]$. The two moves give
\[
 \mathcal T(H C_s A C_{\phi(s)})\simeq
 \mathcal T(C_s H C_s A)\simeq\mathcal T(H C_s C_s A).
\]
The first uses $F^*C_{\phi(s)}=C_s$ in cyclic transport.
Naturality in the original first slot and compatibility
with restriction in the moved slot identify either deletion
with a section of the projective line bundle. These geometric
identifications suffice, since the specified row is the
entire cohomology in its normalized degree on this component. We need no identification of the two section maps
across the cyclic junction.

Consider a cyclically alternating list of length $m+2$.
Each one-deletion list compresses cyclically to a shortest
word and has dimension $h_*$ in the specified row. Exactly
$m+2$ of the $m$-subsets are shortest, obtained by omitting
two cyclically consecutive letters. Indeed each surviving
letter must be followed by a gap with an even number of
omissions, using the diagram twist at the junction. Applying
the Euler identity of the restriction cube to the open list,
whose weight-$m$ row vanishes, gives
\[
                 0=\dim V_0(U)-(m+2)h_*+(m+2)h_* .
\]
Thus $V_0(U)=V_1(U)=0$ by \cite[Theorem~3.3]{ZThreeA}.

For any nonempty list $U$ count its changes of letter, including
the change from the last to the $\phi$-image of the first.
If a shortest $m$-subset exists, the number of changes in
every gap from one selected letter to the next is odd. Hence
the count is at least $m$. If it is greater, some gap has at
least three changes. Inserting two letters there extends
the given subset to a cyclically alternating $(m+2)$-subset.
Restriction to each shortest subset thus factors through
zero. Joint injectivity shows that only lists with exactly
$m$ changes can contribute.

It remains to compare differentials. If no closed slot is
present use Proposition~\ref{prop:open-bound}. Otherwise
move the initial open segment past the graph to begin with a
fixed closed letter $s$. This is allowed also on the second
side, since the open segment commutes with the half twist.
Every list in the cube resolving the open slots now starts
with this $s$. When the count is $m$ there are $m$ successive
nonempty constant runs beginning with the run of $s$, and
possibly one further terminal run of $\phi(s)$. Restrict to
the first $s$ and one letter of each of the next $m-1$ runs.
Discard the entire extra terminal run. By the two deletion
rules this identifies the space with that of the same
alternating $m$-word beginning with $s$. The identification
is independent of choices inside the linear runs, since
the two adjacent sections agree there. If a sublist retaining
the first slot still has $m$ changes, it meets every one of
the first $m$ runs. Otherwise it skips at least two changes
between consecutive retained slots, including the final
comparison with $\phi(s)$. Representatives from the sublist
then compute both identifications, since restrictions to
specified slots commute. Therefore all restrictions between
surviving lists are identities under these identifications.
Choosing one isomorphism on the common shortest word
identifies the two signed row complexes and proves the result.
\end{proof}

\begin{corollary}[A count by gaps]\label{cor:gaps}
Keep the hypotheses of Theorem~\ref{thm:rank-two-lowest}
and assume $m>0$. Expand the positions into simple steps
as in the proof of Theorem~\ref{thm:lowest-mixed}. Write
$C$ for the number of changes in the entire list, with the
twisted comparison at the junction, and set $C=0$ for the
empty list. Write $h_*$ for the multiplicity on a shortest
word. For a word with only open steps the coefficient of
$t^{m/2}$ in either normalized table is $h_*h^L$ if $C=m$
and zero otherwise.

If there is a closed step, start at one such step using
twisted cyclic order. Explicitly, for a list $A B$ with $B$
beginning at the chosen closed step use $B\phi(A)$, applying
$\phi$ to every moved letter and preserving its open or closed
status. Write $a$ for the total number of open simple steps.
Group them into gaps between successive closed letters,
using the $\phi$-image of the initial letter as the final
endpoint. If the first or last letter of any nonempty gap
equals the adjacent endpoint, the coefficient is zero.
Otherwise let $g$ be the number of nonempty gaps, $R$ the
sum of the numbers of constant runs of open letters in
the individual gaps and $z=(C-m)/2$. Then
\[
 [t^{m/2}]P_0=[t^{m/2}]P_1
     = h_*\binom{g}{z}h^{m+a-R+z}
                   \qquad(0\le z\le g,\ z\in\mathbb Z).
\]
The coefficient vanishes for all other $z$.
\end{corollary}

\begin{proof}
For an open word, \eqref{eq:open-bound} and
\eqref{eq:correction-region} force degree $L$. Its multiplicity
up to sign is therefore the Euler characteristic of the row.
By the preceding proof the dimension at a retained set $S$
is $h_*$ if its list has $m$ changes, and zero otherwise.
In the sum with signs $(-1)^{|S|}$ we may contract any
adjacent equal pair, rotating first if necessary. The three
ways of retaining at least one letter of the pair have total
sign factor $-1$. If $C>0$, we reach a cyclically alternating
list of length $C$, of weight $C$ on this label by periodicity.
If $C=m$ this is a shortest word. If $C=0$ all terms vanish.

With a closed step fixed, each surviving deletion preserves
the number $d$ of changes in its gap, including comparisons
with both endpoints. Indeed it cannot increase this number
and the sum must remain $m$. The row thus splits over the
choices of gap counts summing to $m$. Each summand is the
common $h_*$-dimensional space tensored with the gap complexes,
since the restrictions between surviving lists are identities.
The cube degree counts omitted slots and gives the usual
tensor product signs. An empty gap contributes just the
comparison of its endpoints, in cube degree zero.

In a nonempty gap of $n$ slots let $K_d$ consist of the sets
of retained slots with at most $d$ changes. Use the void
complex below the minimum possible count. For $d$ of the
prescribed parity the corresponding factor is the augmented
relative chain complex of $(K_d,K_{d-2})$. A set $S$ of size
$b$ has chain degree $b-1$ and cube degree $n-b$.
Multiplication by $(-1)^{\sum_{j\in S}(j-1)}$, indexing slots
from one in the gap, changes the deletion sign from counting
earlier omitted slots to counting earlier retained slots.
A letter matching its adjacent endpoint gives a cone vertex
in each nonvoid complex, so the factor is acyclic. Two
successive equal letters can be identified in both complexes
without changing relative homology. Indeed the retraction
onto one letter followed by inclusion is contiguous to
the identity, since adding the other copy beside a retained
one does not change the count.

There remain $r\ge1$ alternating interior letters alternating
also with the endpoints. The maximum $d$ is $r+1$. Here
$K_{r+1}$ is the simplex and $K_{r-1}$ its boundary. For
smaller admissible $d\ge0$, $K_d$ is acyclic. To see this,
a set exceeds the bound precisely when it contains an
alternating subsequence of length $k=d+1$ beginning opposite
the left endpoint. Indeed an excess gives at least $d+2$
changes, with the first $d+1$ before the right endpoint.
For $1\le k<r$ the complex avoiding this subsequence is
acyclic. For $k=1$ it is the nonempty simplex on the even
vertices. For $k>1$ deletion of vertex one is a cone on
vertex two, since vertex two cannot start the forbidden
subsequence. The link of vertex one is the avoidance
complex for $(r-1,k-1)$, with the starting color reversed.
Indeed a forbidden subsequence can always use vertex one
as its first letter if that vertex is present. The link
is acyclic by induction, so the union of the deletion and
the star proves the claim.

Thus only $d=r+1$ and $d=r-1$ contribute, one copy in cube
degrees $n-r$ and $n-r+1$, respectively. For $r=1$ the
boundary consists only of the empty face, giving the latter
copy in augmented degree $-1$. Exactly $z$ nonempty gaps
must use the second choice. Adding the cube degrees to $m$
gives the formula.
\end{proof}

\begin{example}
With the cuspidal label of the split $B_2$ example above,
take the word $\bar s\, r\, \bar s\, r$. Its two gaps
both have one interior letter and $C=4$, so $g=R=a=2$
and $z=1$. Either occurrence of $r$ can be the sole retained
open slot. Both tables have coefficient $2h^3$ at $t^1$.

For an interchanged pair $\phi(s)=r$, $\phi(r)=s$, consider
$r\,s\,\bar s$. Starting at the closed slot gives
$\bar s\,s\,r$ with final endpoint $r$. The first open
letter agrees with its left endpoint, so the lowest row
vanishes for every label with $m>0$.
\end{example}

\section{Frobenius on arbitrary completed words}\label{sec:eigen}

We specify the relation to existing results. The motivic
category in \cite[\S2.2]{RouqMot} allows both the orbit
and its whole closure, with the ordinary constant
coefficient. Proposition~2.1 and Corollary~2.2 there give
the semisimplicity statement via realization. Theorem~2.3
gives the rational joint character of the finite group and
Frobenius in each degree, independently of $\ell$. In
particular equality of all the power traces recovers equality
in separate weights. Indeed for a fixed group element
the power traces are sums of powers of distinct nonzero
algebraic eigenvalues, with coefficients equal to the
traces on their generalized eigenspaces. A Vandermonde
matrix separates these coefficients, and every algebraic
conjugate of a Weil number has the same weight.
Together with the eigenvalue constraint
\cite[Corollary~3.3.4(i)]{DMR} and stratification by open
positions, these results imply the qualitative conclusions
below. We give a direct construction of the scalars in the
same matrices as the multiplicities. For open and closed
simple steps see also \cite[Theorem~5.1]{ZConcentration}.

\begin{corollary}[Cohomology on the full completed monoid]
\label{cor:completed-ell}
Here $w_0$ need not be central. Fix $\delta$ with
$\Phi=F^\delta$ a split Frobenius of cardinality $Q=q^\delta$.
For every word $b$ in the completed monoid, each irreducible
$\xi$ of $\Gamma$ and each $i,j$, the weight-$j$ multiplicity
in $H_c^i(X(b),K)$ is independent of $\ell$ and is the same
for all Galois conjugates of $\xi$. On a nonzero such multiplicity
space $\Phi^*$ acts as
\[
                         \zeta_\xi Q^{j/2}
\]
for a root of unity depending only on the label and the fixed
Frobenius data. This scalar can be recovered over the algebraic
numbers, independently of $\ell$. In particular $\Phi^*$ acts
semisimply on $H_c^i(X(b),K)$. On each weight part of this
group the trace of $g(\Phi^*)^r$ is rational and independent
of $\ell$ for $g\in\Gamma$ and $r\ge0$.
\end{corollary}

\begin{proof}

If $\xi$ occurs nowhere one may put $\zeta_\xi=1$ by convention.
For each occurring label the scalar is determined by any
nonzero block. Use just the first evaluation of
Lemma~\ref{lem:deletion-tower} with label $\xi$, without
applying a half twist. It works for arbitrary $w_0$. All the
free chains, products of orbits, restriction maps and bases
by closures of cells in Lemma~\ref{lem:free-ends} can be taken
over the split field of $\Phi$. Indeed one may fix the
initial flag and the root subgroup coordinates over this
field. The tower calculation therefore works with $\Phi$
itself. For the empty word use a single identity position.
Its ordinary complex is obtained from rational
matrices and one may make identical rational choices for
every $\ell$. The translated correspondences and invariant
cycle lists then compute the first differential by rational
intersection numbers before character projection. The proof
of Corollary~\ref{cor:both-gradings} gives independence and
Galois invariance on row homology.

On the list of closed terms of this evaluation the pair
strata of Section~\ref{sec:direct-degrees} are defined over
the split field. Their conditions record only relative
positions and the graph of $F$, which commutes with $\Phi$.
Consequently $\Phi^*$ commutes with the full graded
commutant and with $\Gamma$. On each multiplicity block in
degree $j$ it is a scalar. To compare different lists and
degrees, suppose the same $\xi$ occurs on closed terms $A,B$
in degrees $j,j'$ with scalars $\alpha,\beta$. By duality
the corresponding nonzero block of
$(H^j(A)\otimes H^{2\dim B-j'}(B))^\Gamma$ has scalar
$\alpha Q^{\dim B}/\beta$. The pair-cycle basis forces even
total degree and scalar $Q^{\dim B+(j-j')/2}$. Thus
$\alpha/Q^{j/2}=\beta/Q^{j'/2}$. Stratification by open
words and \cite[Corollary~3.3.4(i)]{DMR} show that some
positive power of this ratio is a root of unity. Hence
the ratio $\zeta_\xi$ is a root of unity.

In the rational algebra of correspondences the
transpose graph of $\Phi$ represents this operator, so on a
nonzero block one may recover the scalar by dividing its
trace in the left multiplication representation of that
block by the dimension of the block. This description is
over the algebraic numbers with the character label fixed.
Finally a given weight occurs in only one column in each
total degree. The scalar action passes to that subquotient
and different weights split by generalized eigenspaces.
For each actual eigenvalue $\alpha_{\xi,j}$ the same matrix
description gives $\alpha_{\sigma\xi,j}=\sigma\alpha_{\xi,j}$
for any Galois automorphism $\sigma$. Consequently the sum
of $\chi_\xi(g)\alpha_{\xi,j}^r$ with the corresponding
multiplicities over $\xi$ is rational, as asserted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The choice of $Q_\theta$ is made at the start of
Section~\ref{sec:projector}. Proposition~\ref{prop:transfer-chains},
Theorem~\ref{thm:all-det-degrees} and
Corollary~\ref{cor:both-gradings} prove \textup{(i)}.
Lemmas~\ref{lem:free-ends}, \ref{lem:deletion-tower} and
\ref{lem:translated-graph} give the finite matrices in
\textup{(ii)}, with the scalar action given by
Corollary~\ref{cor:completed-ell}. The correction and
upper bound are Theorem~\ref{thm:correction}.
Proposition~\ref{prop:open-bound},
Theorems~\ref{thm:lowest-mixed} and
\ref{thm:rank-two-lowest}, and Corollaries~\ref{cor:principal-zero}
and~\ref{cor:gaps} give \textup{(iii)}.
Propositions~\ref{ex:singular-closed} and~\ref{prop:4231}
give the singular cases of Theorem~\ref{thm:small-chains},
which proves \textup{(iv)}.
\end{proof}

\end{document}